\documentclass[11pt]{article}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\rank}{rank}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\Hl}{\mathcal{H}}
\newcommand{\grad}{\nabla}
\newcommand{\sigmin}{\sigma_{\min}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\title{A Superlinear Lower Bound for Maxwell's Equilibrium Problem}
\author{Shiva Kintali\thanks{Email: \texttt{shiva.kintali@gmail.com}
\ \ \ \ \ Homepage:
\href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}.}}
\date{August 1, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $M(n)$ be the supremum of the number of critical points of a Morse
Coulomb potential $V(x)=\sum_{i=1}^{n}q_i/\abs{x-a_i}$ of $n$ distinct
\emph{positive} point charges in $\R^3$. We prove that
\[
M(n)\ \ge\ \bigl(3.596\times10^{-4}-o(1)\bigr)\,n^{3/2}.
\]
Our main two ingredients are a twelve-wave harmonic exponential packet whose
critical points contain an explicitly solvable three-dimensional lattice, and
an exact positive Gauss--Legendre product cubature that realizes an arbitrary
harmonic polynomial of degree $D$ as a rescaled local limit of
$(D+1)(2D+1)$ positive point sources. The packet gives $\Theta(D^3)$
nondegenerate critical points. A certified Arb ball-arithmetic computation
gives the displayed numerical coefficient. A separate elementary argument
proves the same $n^{3/2}$ growth bound with some positive constant, so the
exponent does not depend on the computer-assisted calculation.
\end{abstract}

\section{Introduction and statement}

An equilibrium point of a fixed electrostatic field is a position at which the
force on a test charge vanishes. For a Coulomb potential this is precisely a
critical point of the potential: the conventional electric field is
$-\grad V$, and the sign does not affect its zero set. The
question considered here is how many isolated equilibria can be produced by
$n$ distinct positive point charges in three-dimensional space. The answer is
unknown even in its order of growth.

\subsection{Notation}

Fix $n\ge2$, distinct $a_1,\dots,a_n\in\R^3$ and $q_1,\dots,q_n>0$, and let
\begin{equation}\label{eq:V}
V(x)=\sum_{i=1}^{n}\frac{q_i}{\abs{x-a_i}},
\qquad x\in\R^3\setminus\{a_1,\dots,a_n\}.
\end{equation}
The potential $V$ is harmonic off the sources. Let
$\Crit(V)=\{x\notin\{a_1,\ldots,a_n\}:\grad V(x)=0\}$. We call $V$ \emph{Morse}
if every point of $\Crit(V)$ is nondegenerate. At such a point the Hessian is
nonsingular and has trace $\Delta V=0$; its eigenvalues therefore have both
signs. Thus its Morse index, the number of negative Hessian eigenvalues, is
$1$ or $2$. When $\Crit(V)$ is finite, write $m_1,m_2$ for the respective
numbers of critical points of these two indices.
Unless a subscript indicates otherwise, $\abs{\cdot}$ denotes the Euclidean
norm on vectors and $\norm{\cdot}$ the induced operator norm on linear or
multilinear maps (in particular, matrices). We use the Euclidean inner
product to identify vectors and covectors.

\begin{definition}\label{def:MR}
$M(n)$ is the supremum of $\#\Crit(V)$ over configurations as above for which
$\Crit(V)$ is finite and $V$ is Morse. For an integer $D\ge1$, let $R(D)$ be
the supremum of the number of real nondegenerate critical points of a harmonic
polynomial $P:\R^3\to\R$ of degree at most $D$.
\end{definition}

Thus $M(n)$ is the largest possible number of equilibria, not the number
present in every configuration. The finiteness and Morse hypotheses exclude
nonisolated critical sets and degenerate critical points; all the lower-bound
constructions below are ultimately perturbed, when necessary, so that they lie
in precisely this class.

\subsection{History of known bounds}

The problem goes back to Maxwell's discussion of equipotential surfaces in
his 1873 \emph{Treatise}~\cite{Maxwell}. In the standard
modern reconstruction, the quadratic estimate conventionally attributed to
Maxwell is the conjectural inequality
\begin{equation}\label{eq:maxwell-benchmark}
M(n)\le(n-1)^2.
\end{equation}
The topology forces $n-1$ equilibria, and Maxwell asserted that there could be
at most $(n-1)(n-2)$ additional ones. Maxwell did not supply a complete proof;
Gabrielov, Novikov, and Shapiro~\cite{GNS} reconstruct the argument, explain its unproved
geometric step, and formulate~\eqref{eq:maxwell-benchmark} as the Maxwell
conjecture. Early critical-point-theoretic treatments include
Kiang's study of nondegenerate Newtonian potentials~\cite{Kiang} and the work
of Morse and Cairns, who apparently independently posed the problem of finding
an upper bound~\cite[p.~293]{MorseCairns}.

\paragraph{The universal topological baseline.}
For a positive Morse configuration, harmonicity permits only Morse indices
$1$ and $2$, and the global degree relation is
\begin{equation}\label{eq:intro-degree}
m_2-m_1=n-1,
\qquad
\#\Crit(V)=n-1+2m_1.
\end{equation}
Proposition~\ref{prop:degree} gives a self-contained proof. Consequently every
admissible configuration has at least $n-1$ equilibria and
\begin{equation}\label{eq:intro-parity}
\#\Crit(V)\equiv n-1\pmod 2.
\end{equation}
The lower bound is sharp as a statement about \emph{every} configuration:
collinear positive charges have exactly one equilibrium in each interval
between consecutive sources, all of index $2$. In particular
$M(n)\ge n-1$, and the elementary two-charge case has $M(2)=1$.

\paragraph{General upper bounds.}
Gabrielov, Novikov, and Shapiro~\cite{GNS} proved the first universal finite bound on the
number of nondegenerate equilibria, without geometric restrictions, using
fewnomial theory. In the present notation, their estimate is
\[
M(n)\le 4^{n^2}(3n)^{2n}.
\]
Zolotov subsequently used the Thom--Milnor theorem for inverse-power
potentials~\cite{Zolotov}; specializing his result to the Coulomb potential in
$\R^3$ gives
\[
M(n)\le 5\,9^{n+3}.
\]
The best currently known general estimate, due to Edelsbrunner, Fillmore, and
Oliveira~\cite{EFO}, is
\begin{equation}\label{eq:known-upper}
M(n)\le 2^n(3n-2)^3.
\end{equation}
Their theorem is stated after fixing the strengths and all but one source and
placing the remaining source generically. We record why their algebraization
gives~\eqref{eq:known-upper} directly for the Morse class in
Definition~\ref{def:MR}. Write $a_i=(a_{i1},a_{i2},a_{i3})$, put
$r_i=\abs{x-a_i}$, and introduce variables $u_i$ together with the polynomials
\[
Q_i(x,u)=u_i^2-\sum_{s=1}^3(x_s-a_{is})^2,
\qquad
R_j(x,u)=\sum_{i=1}^n q_i(x_j-a_{ij})
\prod_{\ell\ne i}u_\ell^3.
\]
Here $1\le i\le n$ and $1\le j\le3$; the two types of polynomial have degrees
$2$ and $3n-2$, respectively. At a real equilibrium, take $u_i=r_i>0$.
The $u$-Jacobian of $Q=(Q_1,\ldots,Q_n)$ is the invertible matrix
$2\operatorname{diag}(r_1,\ldots,r_n)$. Eliminating $u$ locally by $Q=0$, the
Schur complement of the Jacobian of $(R,Q)$ is the derivative of
$R(x,r(x))$. Since
\[
R(x,r(x))=-\left(\prod_{i=1}^n r_i^3\right)\grad V(x),
\]
this Schur complement at a critical point is
$-(\prod_i r_i^3)D^2V(x)$ and is invertible. Every Morse equilibrium therefore
lifts to a nonsingular isolated zero of the complexified polynomial system.
Affine B\'ezout bounds the number of such zeros by the product of the degrees,
$2^n(3n-2)^3$, proving~\eqref{eq:known-upper} without a genericity assumption.
In particular, $M(n)$ is a finite integer for every $n\ge2$.

Sharper results are known under additional restrictions and for small $n$.
Every equilibrium of positive coplanar sources lies in the source plane: away
from that plane, the normal component of $\grad V$ has a fixed nonzero sign.
For the resulting planar problem, Killian proved the upper bound $2^{2n-2}(3n-2)^2$,
which is not an upper bound for unrestricted spatial
configurations~\cite{Killian}. For three charges, Gabrielov, Novikov, and
Shapiro first obtained the special upper bound $12$~\cite{GNS}. Restricted three-charge
analyses include Tsai's proof of the four-point bound for equilateral and
isosceles-right configurations~\cite{TsaiSpecial}, Peretz's
argument-principle derivation of a planar three-charge bound of
$12$~\cite{Peretz}, and Tsai's proof that three equal positive charges
have at most four equilibria~\cite{TsaiEqual}. Other exact or symbolic
studies of special geometries include Bilogliadov's regular-polygon
analysis~\cite{Bilogliadov} and the planar three- and four-charge bifurcation
computations of Uteshev and Yashina~\cite{UteshevYashina}. Most recently,
Gabrielov, Dm.~Novikov,
T.~Novikov, and Shapiro proved that three arbitrary positive charges have at
most six nondegenerate equilibria~\cite{GNNS}. Three equal charges at the
vertices of an equilateral triangle have four nondegenerate equilibria, so
\begin{equation}\label{eq:M3}
4\le M(3)\le6.
\end{equation}
Together with~\eqref{eq:intro-parity}, this leaves the two possibilities
$M(3)=4$ and $M(3)=6$. Lee and Tsai constructed four coplanar positive
charges with nine nondegenerate equilibria, giving $M(4)\ge9$~\cite{LeeTsai}.
Their nine-solution parameter region is open and avoids the bifurcation locus,
so the planar critical points can be chosen nondegenerate. On the source
plane the mixed normal derivatives vanish and
\[
\partial_{zz}V(x,y,0)
=-\sum_i\frac{q_i}{\abs{(x,y,0)-a_i}^3}<0.
\]
Consequently planar nondegeneracy is also nondegeneracy in $\R^3$.

\paragraph{Lower bounds.}
Beyond the universal baseline $M(n)\ge n-1$, the first large families still
had only linear growth. Edelsbrunner, Fillmore, and Oliveira iterated a
square-antiprism construction. For every $\ell\ge1$, they construct
$n_\ell=8^\ell$ equal positive charges with
$\frac{25}{7}(8^\ell-1)$ distinct equilibria. The equilibria retained by the
construction are nondegenerate and persist through the iteration; an
arbitrarily small generic
perturbation makes the complete potential Morse without losing them, placing
the construction in the class of Definition~\ref{def:MR}~\cite{EFO}. Hence
\begin{equation}\label{eq:EFO-lower}
M(8^\ell)\ge \frac{25}{7}\bigl(8^\ell-1\bigr),
\qquad
\limsup_{n\to\infty}\frac{M(n)}n\ge\frac{25}{7}.
\end{equation}
Notice that the first inequality is on the sparse subsequence $8^\ell$; it
does not imply a coefficient $25/7$ for every $n$.

Arathoon, Ball, and Kvalheim then found five positive charges with at least
$24$ nondegenerate equilibria. A sufficiently small perturbation of the
charge strengths makes the entire critical set finite and Morse while
retaining those points, and hence $M(5)\ge24>16=(5-1)^2$.
This disproves the literal Maxwell inequality~\eqref{eq:maxwell-benchmark}.
Their iterated local bifurcation gives, for every $m\ge0$,
\[
M(3+2m)\ge4+20m,
\]
or equivalently
\begin{equation}\label{eq:ABK-lower}
M(n)\ge
\begin{cases}
10n-26,&n\ge3\text{ odd},\\
10n-36,&n\ge4\text{ even},
\end{cases}
\end{equation}
where the even case follows from Proposition~\ref{prop:monotone}
below~\cite{ABK}. All previously known
asymptotic constructions for the physical Coulomb exponent were linear, and our
Theorem~\ref{thm:main} is the first superlinear lower bound for positive
Coulomb charges.

Complementary work concerns computation rather than extremal counting.
Ghosh, Goldberg, and Hollender give algorithms and complexity results for
finding approximate equilibria of a specified electrostatic
potential~\cite{GhoshGoldbergHollender}. This does not furnish a bound on
$M(n)$, but it places the counting problem in a broader algorithmic context.
For a broader perspective on equilibrium questions in classical
electrostatics, including the Dyson--Lenard theorem, see the survey of Abanov,
Hayford, Khavinson, and Teodorescu~\cite{AbanovEtAl}.

\subsection{Two structural facts}

The following propositions are well known. We present the proofs here for the sake of completeness.

\begin{proposition}[Global degree identity]\label{prop:degree}
If $V$ is Morse with finitely many critical points then $m_2-m_1=n-1$, so
$\#\Crit(V)=2m_1+(n-1)$.
\end{proposition}

\begin{proof}
Put $Q=\sum_i q_i$. Choose $R$ large and $r_1,\ldots,r_n>0$ small enough that
the closed balls $\bar B(a_i,r_i)$ are pairwise disjoint and contained in
$B(0,R)$, every critical point belongs to
\[
\Omega=B(0,R)\setminus\bigcup_i\bar B(a_i,r_i),
\]
and $\grad V$ is nonzero on $\partial\Omega$. On the outer sphere, uniformly
as $R\to\infty$,
\[
\grad V(x)=-Q\frac{x}{\abs{x}^3}
+O(\abs{x}^{-3}),
\]
so the straight-line homotopy to $-Qx/\abs{x}^3$ avoids zero for sufficiently
large $R$. Hence the normalized field on the outer boundary is homotopic to
the antipodal map of $\mathbb S^2$ and has degree $-1$. On the sphere
$x=a_i+r_i u$, parametrized by $u\in\mathbb S^2$ with its standard orientation,
\[
\grad V(a_i+r_i u)=-\frac{q_i}{r_i^2}u+O(1)
\qquad(r_i\downarrow0),
\]
uniformly in $u$. Its normalized field is therefore also homotopic to the
antipodal map and has degree $-1$ in the standard sphere orientation. The
orientation induced on this sphere as an inner component of
$\partial\Omega$ is the opposite one, so its boundary contribution is $+1$.

The degree theorem for vector fields now identifies the degree of
$\grad V/\abs{\grad V}$ on the oriented boundary $\partial\Omega$ with the sum
of the local indices of the zeros in $\Omega$. A Morse critical point of index
$k$ has local index $\sgn\det D^2V=(-1)^k$. Consequently $-m_1+m_2=-1+n$,
which is the asserted identity.
\end{proof}

\begin{proposition}[Monotonicity]\label{prop:monotone}
$M(n+1)\ge M(n)$ for every $n\ge2$.
\end{proposition}

\begin{proof}
Start with any Morse $n$-charge potential $V_0$ having finitely many critical
points, and choose a point $b$ distinct from the sources and the critical
points. Place at $b$ a positive charge of strength $t$, and denote the
resulting potential by
\[
V_t(x)=V_0(x)+\frac{t}{\abs{x-b}}.
\]
On small, pairwise disjoint closed neighbourhoods of the critical points of
$V_0$ that avoid $b$ and the sources, one has $V_t\to V_0$ in $C^2$ as
$t\downarrow0$. The implicit function theorem therefore shows that all of
those critical points persist, and remain nondegenerate, for small $t>0$.

It remains to arrange that the entire new potential is Morse. Put $N=n+1$ and
fix the resulting positive strengths $\mathbf q=(q_1,\ldots,q_n,t)$. Let
$\mathcal A_N\subset(\R^3)^N$ be the open set of ordered, pairwise distinct
source locations, and consider the open incidence manifold
\[
\mathcal I_N=\{(\mathbf a,x)\in\mathcal A_N\times\R^3:
x\ne a_i\text{ for every }i\}
\]
and the universal field $\mathcal E:\mathcal I_N\to\R^3$,
\[
\mathcal E(\mathbf a,x)
=-\sum_i q_i\frac{x-a_i}{\abs{x-a_i}^3}.
\]
Its derivative with respect to any one location $a_i$ is
\[
\frac{q_i}{\abs{x-a_i}^3}
\bigl(I-3u_i u_i^{\mathsf T}\bigr),
\qquad u_i=\frac{x-a_i}{\abs{x-a_i}},
\]
whose eigenvalues are $q_i\abs{x-a_i}^{-3}(1,1,-2)$; hence $\mathcal E$ is a
submersion on $\mathcal I_N$. Consequently $\mathcal Z=\mathcal E^{-1}(0)$ is
an embedded $C^\infty$ submanifold of $\mathcal I_N$ of codimension $3$. Let
$\pi:\mathcal Z\to\mathcal A_N$ be the restriction of the projection
$(\mathbf a,x)\mapsto\mathbf a$. By Sard's theorem applied to $\pi$, the set
of critical values of $\pi$ has measure zero in $\mathcal A_N$; and
$\mathbf a$ is a regular value of $\pi$ precisely when the slice
$x\mapsto\mathcal E(\mathbf a,x)$ is transverse to $0$, that is, when every
equilibrium is nondegenerate. Indeed, at $(\mathbf a,x)\in\mathcal Z$ one has
\[
T_{(\mathbf a,x)}\mathcal Z
=\{(\dot{\mathbf a},\dot x):
D_{\mathbf a}\mathcal E\,\dot{\mathbf a}
+D_x\mathcal E\,\dot x=0\}.
\]
Because $D_{\mathbf a}\mathcal E$ is surjective, the restriction of the
projection to this tangent space is surjective if and only if
$D_x\mathcal E$ is surjective. (We use Sard directly rather than a
parametric-transversality theorem for a product family, because
$\mathcal I_N$ is an open subset of $\mathcal A_N\times\R^3$ and not a
product; $\pi$ is smooth on the manifold $\mathcal Z$, which is all Sard
requires. Second countability of $\mathcal Z$ makes the measure-zero
conclusion global, so no compact exhaustion is needed.)  The complement of a
measure-zero set is dense, so we may choose such a configuration arbitrarily
close to the current one. At a zero of the slice, its derivative in $x$ is
$D^2V$; transversality therefore says precisely that the new potential is
Morse. The already-persisting critical points survive this further small
perturbation.

For completeness, the critical set of this Morse potential is finite. Let
$C$ be the convex hull of the sources. If $x\notin C$, strict separation gives
a vector $v$ with $v\cdot(x-a_i)>0$ for every $i$, and hence
\[
v\cdot\mathcal E(\mathbf a,x)
=-\sum_i q_i\frac{v\cdot(x-a_i)}{\abs{x-a_i}^3}<0.
\]
Thus every equilibrium lies in $C$. Moreover, uniformly for
$u\in\mathbb S^2$,
\[
\mathcal E(\mathbf a,a_i+r u)=-\frac{q_i}{r^2}u+O(1)
\qquad(r\downarrow0),
\]
so there are radii $r_i>0$ for which the punctured balls
$B(a_i,r_i)\setminus\{a_i\}$ contain no equilibria. Consequently
\[
\Crit(V)=\mathcal E(\mathbf a,\cdot)^{-1}(0)\cap K,
\qquad
K=C\setminus\bigcup_i B(a_i,r_i).
\]
The set $K$ is compact, and the displayed zero set is closed in $K$, hence
compact. Because transversality makes it a zero-dimensional submanifold, it
is also discrete and therefore finite.

This construction starts from every admissible $n$-charge potential and
preserves all of its critical points, so taking suprema gives
$M(n+1)\ge M(n)$. The same transversality and compactness argument, applied
without first adding a charge, also shows that the class defining $M(n)$ is
nonempty for every $n\ge2$.
\end{proof}

\subsection{The main theorem and proof strategy}

\begin{theorem}[Main]\label{thm:main}
\[
\liminf_{n\to\infty}\frac{M(n)}{n^{3/2}}\ge c_0,
\qquad
c_0=\frac{1.0172\times10^{-3}}{2\sqrt2}
=3.596345089\ldots\times10^{-4}.
\]
Equivalently,
\[
\boxed{\ M(n)\ \ge\ \bigl(c_0-o(1)\bigr)n^{3/2}.\ }
\]
Here the $o(1)$ term may be taken nonnegative and tends to zero as
$n\to\infty$. In particular $M(n)=\Omega(n^{3/2})$, and the positivity of
the implicit constant in this qualitative conclusion has a proof that uses no
numerical computation.
\end{theorem}

Combining Theorem~\ref{thm:main} with~\eqref{eq:known-upper} gives the current
rigorous asymptotic window
\begin{equation}\label{eq:known-window}
\bigl(c_0-o(1)\bigr)n^{3/2}
\le M(n)\le 2^n(3n-2)^3.
\end{equation}
Although~\eqref{eq:maxwell-benchmark} is false, its quadratic scale remains a
useful benchmark. The new $n^{3/2}$ lower bound does not reach that scale, and
the gap in~\eqref{eq:known-window} remains substantial.

The proof occupies Sections~\ref{sec:persistence}--\ref{sec:main} and has two
main stages. First, a twelve-wave harmonic exponential packet is chosen so
that its critical set contains an explicitly solvable three-dimensional
lattice. Quantitative persistence and Taylor truncation turn the packet into
degree-$D$ harmonic polynomials and prove
\[
R(D)\ge
\bigl(1.0172\times10^{-3}-o(1)\bigr)D^3.
\]
Second, an exact positive Gauss--Legendre product cubature on $\Sph$ realizes
the local jet of every such polynomial using
\[
N_D=(D+1)(2D+1)
\]
positive Coulomb sources. Positivity of the cubature weights is what enforces
positivity of every physical charge. Rescaling and persistence give
$M(N_D)\ge R(D)$. When $n=N_D$, the exact identity
$D=(\sqrt{8n+1}-3)/4$ gives
$D^3=(1+o(1))n^{3/2}/(2\sqrt2)$ and hence the coefficient $c_0$ above. For
every $n\ge6$, put
\[
D_n=\left\lfloor\frac{\sqrt{8n+1}-3}{4}\right\rfloor
\]
so that $N_{D_n}\le n$. Proposition~\ref{prop:monotone} then passes the bound
from $N_{D_n}$ to $n$, while $D_n=(1+o(1))\sqrt{n/2}$.

The displayed numerical coefficient comes from a certified lower bound for an
explicit three-dimensional volume. The certificate uses Arb
midpoint-radius ball arithmetic~\cite{Johansson}; all comparisons needed by
the proof are interval-certified rather than inferred from floating-point
output. A separate elementary positive-volume argument proves
$R(D)\ge cD^3$ for some $c>0$, so the exponent $3/2$ is independent of the
computer-assisted estimate. The certificate files are publicly available at
\href{https://github.com/shivakintali/Maxwell-Superlinear/}
{\texttt{github.com/shivakintali/Maxwell-Superlinear} }

\section{Persistence and realization}\label{sec:persistence}

\subsection{Abstract persistence}

For a function $f$ of class $C^m$ on a neighbourhood of a compact set $K$, set
\[
\norm{f}*{C^m(K)}
=\max*{0\le j\le m}\sup_{X\in K}\norm{D^j f(X)},
\]
where $\norm{D^0f(X)}=\abs{f(X)}$ and the higher derivatives carry their
induced Euclidean operator norms.

\begin{theorem}[Persistence]\label{thm:persist}
Let $K\subset\R^3$ be nonempty and compact, and let $H\in C^2$ on a
neighbourhood of $K$ with
\begin{enumerate}[label=\rm(P\arabic*),leftmargin=2.2em]
\item every critical point of $H$ in $K$ nondegenerate,
\item no critical point of $H$ on $\partial K$.
\end{enumerate}
Put $Z=\Crit(H)\cap K$, $R=\#Z<\infty$. Then there is $\eta>0$, depending only
on $H$ and $K$, such that every $F\in C^2$ on a neighbourhood of $K$ with
$\norm{F-H}_{C^2(K)}<\eta$ has exactly $R$ critical points in $K$, all
nondegenerate, one near each point of $Z$, with the same corresponding Morse
indices. Moreover the correspondence may be localized quantitatively: given
any $\varepsilon>0$, the number $\eta$ may be chosen (depending on $H$, $K$ and
$\varepsilon$) so that the critical point of $F$ associated with $p\in Z$ lies
in $B(p,\varepsilon)$ for every $p$.
\end{theorem}

\begin{proof}
$Z$ is closed in $K$ and hence compact. Its points are isolated because their
Hessians are nonsingular. If $Z$ were infinite, compactness would give an
accumulation point in $Z$, contradicting this isolation; hence $Z$ is finite. If
$Z=\varnothing$, let $m=\min_K\abs{\grad H}>0$. Whenever
$\norm{F-H}_{C^2(K)}<m$, the inequality
$\abs{\grad F}\ge m-\norm{F-H}_{C^2(K)}>0$ on $K$ gives the conclusion.

Assume henceforth that $Z\ne\varnothing$. Condition (P2) places every point of
$Z$ in $\operatorname{int}K$. For
$p\in Z$ put $\sigma_p=\sigmin(D^2H(p))>0$ (the smallest singular value) and
choose $r_p>0$ so that
(i) the balls $\bar B(p,r_p)$ are pairwise disjoint, are contained in
$\operatorname{int}K$, and contain no other point of $Z$,
(ii) $\norm{D^2H(X)-D^2H(p)}<\sigma_p/3$ on $\bar B(p,r_p)$. Let
$K'=K\setminus\bigcup_{p\in Z}B(p,r_p)$, compact and critical-point free, so
$\abs{\grad H}\ge\delta'>0$ there. Put
\[
\delta=\min_{p}\min_{\abs{X-p}=r_p}\abs{\grad H(X)}>0,
\qquad
\eta=\min\bigl(\tfrac12\delta,\ \tfrac12\delta',\
\min_p\tfrac{\sigma_p}{3}\bigr).
\]
Let $\norm{F-H}_{C^2(K)}<\eta$.

\emph{Existence and count.}  On $\partial B(p,r_p)$ the homotopy
$G_t=(1-t)\grad H+t\grad F$ satisfies
$\abs{G_t}\ge\abs{\grad H}-\abs{\grad F-\grad H}>
\delta-\eta\ge\delta/2$. The point $p$ is the only zero of $\grad H$ in
$B(p,r_p)$, so invariance and the local formula for Brouwer degree give
\[
\deg(\grad F,B(p,r_p),0)
=\deg(\grad H,B(p,r_p),0)
=\sgn\det D^2H(p)=\pm1.
\]
Thus $\grad F$ has a zero in $B(p,r_p)$.

\emph{Uniqueness in each ball.}  For $X\in\bar B(p,r_p)$,
$\norm{D^2F(X)-D^2H(p)}<\sigma_p/3+\sigma_p/3$, so for $u,v\in\bar B(p,r_p)$
\[
\begin{split}
\abs{\grad F(u)-\grad F(v)}
&\ge \abs{D^2H(p)(u-v)}\\
&\quad-\int_0^1
\norm{D^2F\bigl(v+t(u-v)\bigr)-D^2H(p)}\,
\abs{u-v}\,dt\\
\ge\bigl(\sigma_p-\tfrac23\sigma_p\bigr)\abs{u-v},
\end{split}
\]
so $\grad F$ is injective on the ball and the zero $q_p$ is unique.

\emph{Nondegeneracy and index.}
$\norm{D^2F(q_p)-D^2H(p)}<\tfrac23\sigma_p<\sigma_p$, so $D^2F(q_p)$ is
invertible. The same perturbation estimate shows that every matrix on the
segment
\[
t\longmapsto D^2H(p)+t\bigl(D^2F(q_p)-D^2H(p)\bigr),
\qquad 0\le t\le1,
\]
is invertible. These matrices are symmetric, so no eigenvalue can change sign
along the segment; $q_p$ and $p$ therefore have the same Morse index.

\emph{No further critical points.}  On $K'$,
$\abs{\grad F}\ge\delta'-\eta\ge\tfrac12\delta'>0$. Hence the points $q_p$,
$p\in Z$, are all the critical points of $F$ in $K$.

\emph{Localization.}  Given $\varepsilon>0$, the radii $r_p$ above may in
addition be required to satisfy $r_p\le\varepsilon$, since conditions (i) and
(ii) persist under shrinking. The resulting $\eta$ then forces
$q_p\in B(p,r_p)\subseteq B(p,\varepsilon)$, which is the localized statement.
\end{proof}

\begin{remark}
In every application below $F$ and $H$ are harmonic. If
$K\subset\operatorname{int}K_1$ and both functions are harmonic on a
neighbourhood of the compact set $K_1$, the interior estimates give, for every
$m\ge0$,
\[
\norm{F-H}*{C^m(K)}\le C*{m,K,K_1}\norm{F-H}_{C^0(K_1)}.
\]
Thus locally uniform convergence of harmonic functions gives $C^\infty$
convergence on compact subsets, which is the form used below.
\end{remark}

\subsection{Quantitative persistence}

\begin{lemma}\label{lem:quant}
Let $\Phi$ be of class $C^3$ on a neighbourhood of $\bar B(p,r)$, with
$\grad\Phi(p)=0$, $H=D^2\Phi(p)$, and $\sigma=\sigmin(H)>0$. Suppose that,
for some $K>0$,
\[
\norm{D^3\Phi(X)[v,v,\cdot]}\le K\abs{v}^2
\qquad(X\in\bar B(p,r),\ v\in\R^3).
\]
If
$0<r\le\sigma/K$, then
\[
\abs{\grad\Phi(X)}\ \ge\ \sigma r-\frac K2r^2
\ \ge\ \frac{\sigma r}{2}=:\delta
\qquad\text{whenever }\abs{X-p}=r,
\]
and every continuous map $G:\bar B(p,r)\to\R^3$ with
$\sup_{\bar B(p,r)}\abs{G-\grad\Phi}<\delta$ has
$\deg(G,B(p,r),0)=\sgn\det H=\pm1$; in particular $G$ vanishes somewhere in
$B(p,r)$.
\end{lemma}

\begin{proof}
Taylor's formula with integral remainder gives
\[
\grad\Phi(p+v)
=Hv+\int_0^1(1-s)D^3\Phi(p+sv)[v,v,\cdot]\,ds.
\]
Consequently
$\abs{\grad\Phi(p+v)}\ge\sigma\abs{v}-\tfrac K2\abs{v}^2$, which at
$\abs{v}=r$ is at least $\sigma r-Kr^2/2\ge\sigma r/2$. On
$\partial B(p,r)$,
\[
\bigl|(1-t)\grad\Phi(X)+tH(X-p)\bigr|
\ \ge\ \sigma r-\tfrac K2r^2>0,
\]
so $\grad\Phi$ is homotopic there to the invertible linear field $H(X-p)$.
It follows that
\[
\deg(\grad\Phi,B(p,r),0)=\sgn\det H.
\]
For the final homotopy, on $\partial B(p,r)$ one has
\[
\abs{(1-t)\grad\Phi+tG}
\ge\delta-\sup_{\bar B(p,r)}\abs{G-\grad\Phi}>0.
\]
Thus the degrees of $G$ and $\grad\Phi$ agree.
\end{proof}

\begin{corollary}\label{cor:many}
If $p_1,\dots,p_R$ are nondegenerate critical points of $\Phi$ with disjoint
balls as in Lemma~\ref{lem:quant}, and if $G$ is continuous on their union with
$\sup_{\bigcup_i\bar B(p_i,r_i)}\abs{G-\grad\Phi}<\min_i\delta_i$, then $G$ has at
least $R$ zeros. If $G=\grad P$ for a $C^2$ function $P$ defined on a
neighbourhood of the union of the balls, and all its critical points in that
union are nondegenerate, each ball contains at least one nondegenerate critical
point of $P$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:quant} gives nonzero degree, and hence at least one zero of $G$,
in each ball. The balls are disjoint, so these zeros are distinct. Under the
final hypothesis, every critical point of $P$ in these balls is nondegenerate.
\end{proof}

\subsection{From a harmonic jet to positive charges}

Let $L_l$ denote the Legendre polynomial normalized by $L_l(1)=1$. For
$a\ne0$ and $\abs{x}<\abs{a}$, the Laplace expansion is
\[
\frac1{\abs{x-a}}=\frac1{\abs{a}}\sum_{l\ge0}Z_l(b;x),\qquad
b=\frac{a}{\abs{a}^2},\qquad
Z_l(b;x)=\abs{b}^l\abs{x}^l L_l(\hat b\cdot\hat x).
\]
The series converges absolutely and locally uniformly in the ball
$\abs{x}<\abs{a}$. Here hats denote unit vectors, and $Z_l$ is understood by
its polynomial continuation whenever $b=0$ or $x=0$. The solid zonal harmonic $Z_l$ is a
polynomial, homogeneous of degree $l$ in each of $b$ and $x$. Write $\Hl_l$
for the $(2l+1)$-dimensional space of harmonic homogeneous polynomials of
degree $l$ on $\R^3$.

Let $d\sigma$ be normalized surface measure on $\Sph$. The spherical-harmonic
addition theorem gives the reproducing identity
\begin{equation}\label{eq:zonal-reproduce}
(2l+1)\int_{\Sph}Z_l(b;\omega)h(\omega)\,d\sigma(\omega)=h(b),
\qquad b\in\R^3,\quad h\in\Hl_l.
\end{equation}
With $w_i=q_i/\abs{a_i}$, a finite Coulomb potential has, for
$\abs{x}<\min_i\abs{a_i}$, the expansion
\begin{equation}\label{eq:moments}
V(x)=\sum_{l\ge0}V_l(x),\qquad V_l(x)=\sum_i w_i Z_l(b_i;x),
\end{equation}
where $b_i=a_i/\abs{a_i}^2$. Taking the inner product of $V_l|_{\Sph}$ with
an arbitrary $h\in\Hl_l$ in~\eqref{eq:zonal-reproduce} gives
\[
(2l+1)\int_{\Sph}V_l(\omega)h(\omega)\,d\sigma(\omega)
=\sum_i w_i h(b_i).
\]
Since $V_l\in\Hl_l$, it follows that
\begin{equation}\label{eq:moment-equivalence}
V_l\equiv0
\quad\Longleftrightarrow\quad
\sum_i w_i h(b_i)=0\quad\text{for every }h\in\Hl_l.
\end{equation}

\begin{lemma}[Coulomb realization]\label{lem:coulomb}
Let $D\ge1$, let $b_1,\dots,b_n\in\R^3\setminus\{0\}$ be distinct, put
$\beta=\max_i\abs{b_i}$, and define
\[
W:=\bigoplus_{l=1}^{D}\Hl_l,\qquad
\dim W=\sum_{l=1}^D(2l+1)=D^2+2D.
\]
Define the linear map
\[
A:\R^n\to W,\qquad
A(w)=\Bigl(x\mapsto\sum_i w_i Z_l(b_i;x)\Bigr)*{l=1}^{D}.
\]
Assume:
\begin{enumerate}[label=\rm(R\arabic*),leftmargin=2.2em]
\item $A$ is surjective;
\item there is $w^*\in\R^n_{>0}$ with
$A(w^*)=(0,\dots,0,h_D)$ and $h_D\ne0$.
\end{enumerate}
Given arbitrary $h_l\in\Hl_l$$(1\le l\le D-1)$, use (R1) to choose $u_l\in\R^n$ with $A(u_l)$ equal to
$h_l$ in degree $l$ and $0$ elsewhere, and set
\[
w(\varepsilon)=w^*+\sum*{l=1}^{D-1}\varepsilon^{D-l}u_l,\qquad
a_i=\frac{b_i}{\abs{b_i}^2},\qquad
q_i(\varepsilon)=\frac{w_i(\varepsilon)}{\abs{b_i}},
\]
and let
\[
V_\varepsilon(x)=\sum_{i=1}^n
\frac{q_i(\varepsilon)}{\abs{x-a_i}}.
\]
Then $q_i(\varepsilon)>0$ for all small $\varepsilon>0$ and, for every $R_0>0$,
\[
\varepsilon^{-D}\bigl(V_\varepsilon(\varepsilon X)-V_\varepsilon(0)\bigr)
\longrightarrow H(X):=\sum_{l=1}^{D}h_l(X)
\quad\text{in }C^\infty\text{ on }\abs{X}\le R_0.
\]
\end{lemma}

\begin{proof}
The inversion $b\mapsto b/\abs{b}^2$ is an involution of
$\R^3\setminus\{0\}$, so the source locations $a_i$ are distinct. Moreover,
$w_i(\varepsilon)\to w_i^*>0$ for every $i$; since there are finitely many
coordinates, all $w_i(\varepsilon)$, and hence all $q_i(\varepsilon)$, are
positive for sufficiently small $\varepsilon>0$. The identities
$\abs{a_i}=\abs{b_i}^{-1}$ and
$q_i(\varepsilon)/\abs{a_i}=w_i(\varepsilon)$ show that the $w_i(\varepsilon)$
are exactly the weights in~\eqref{eq:moments}.

By linearity of $A$, the degree-$l$ term $V_l^{(\varepsilon)}$ in that expansion
is
\[
V_l^{(\varepsilon)}=\varepsilon^{D-l}h_l,
\qquad 1\le l\le D,
\]
where the case $l=D$ is (R2). Since $V_0^{(\varepsilon)}=V_\varepsilon(0)$
and every $V_l^{(\varepsilon)}$ is homogeneous of degree $l$, it follows that
\[
V_\varepsilon(\varepsilon X)-V_\varepsilon(0)
=\varepsilon^{D}H(X)+\sum_{l>D}\varepsilon^{l}V_l^{(\varepsilon)}(X).
\]

For fixed $R_0$, this expansion is valid on $\abs{X}\le2R_0$ once
$2\varepsilon\beta R_0<1$. Since $\abs{L_l(t)}\le1$ for
$-1\le t\le1$ and $w(\varepsilon)\to w^*$,
\[
\abs{Z_l(b;x)}\le(\abs{b}\,\abs{x})^l,
\qquad \sum_i\abs{w_i(\varepsilon)}\le C
\]
for all sufficiently small $\varepsilon$, with $C$ independent of $l$ and
$\varepsilon$. In particular,
$\abs{V_l^{(\varepsilon)}(X)}\le C(\beta R_0)^l$ on
$\abs{X}\le R_0$. Thus, after division by $\varepsilon^D$, the tail on
$\abs{X}\le R_0$ is bounded by
\[
C(\beta R_0)^D\sum_{k\ge1}(\varepsilon\beta R_0)^k,
\]
which tends to $0$ as $\varepsilon\downarrow0$.

Set
$T_\varepsilon(X)=\varepsilon^{-D}
\bigl(V_\varepsilon(\varepsilon X)-V_\varepsilon(0)\bigr)-H(X)$.
The preceding estimate with $2R_0$ in place of $R_0$ shows that
$T_\varepsilon\to0$ uniformly on $\bar B(0,2R_0)$. The singularities
$a_i/\varepsilon$ in the rescaled coordinates lie outside this ball when
$\varepsilon$ is small. Both the rescaled potential and $H$ are harmonic
there, so $T_\varepsilon$ is harmonic there. The interior estimates imply,
for every multi-index $\alpha$,
\[
\sup_{\abs{X}\le R_0}\abs{D^\alpha T_\varepsilon(X)}
\le C_{\alpha,R_0}
\sup_{\abs{X}\le2R_0}\abs{T_\varepsilon(X)}\longrightarrow0.
\]
This is the asserted $C^\infty$ convergence.
\end{proof}

\section{\texorpdfstring{$R(D)=\Theta(D^3)$}{R(D) = Theta(D cubed)}}\label{sec:packet}

\subsection{The packet and its critical lattice}

For $\lambda>0$ set
\begin{equation}\label{eq:phi}
\Phi_\lambda(x,y,z)=\cos x\,\cos y\,\cosh(\sqrt2 z)
+\lambda\cos(\sqrt2 z)\cosh(\sqrt2 x).
\end{equation}

\begin{lemma}\label{lem:harmonic}
$\Delta\Phi_\lambda=0$.
\end{lemma}

\begin{proof}
The three second derivatives contribute factors $-1,-1,+2$ to the first term
and $+2,0,-2$ to the second; both sum to $0$.
\end{proof}

As a null-exponential packet $\Phi_\lambda=\sum_\nu A_\nu e^{k_\nu\cdot X}$ it has
twelve waves:
\[
\begin{array}{ccc}
\toprule
\text{number}&k&A_\nu\\
\midrule
8&(\pm i,\pm i,\pm\sqrt2)&1/8\\
4&(\pm\sqrt2,0,\pm i\sqrt2)&\lambda/4\\
\bottomrule
\end{array}
\]
All signs in each row are chosen independently.
Every wave vector satisfies $k\cdot k=0$ and $\abs k=2$, where $\abs{\cdot}$
is the standard Hermitian norm on $\mathbb C^3$ in the latter expression.

\begin{proposition}\label{prop:lattice}
Put $x_j=(j+\tfrac12)\pi$, $z_m=m\pi/\sqrt2$ $(j,m\in\Z)$ and
\begin{equation}\label{eq:gamma}
\gamma_{jm}=(-1)^{j+m}\,\frac{\sqrt2\,\lambda\sinh(\sqrt2 x_j)}{\cosh(m\pi)}.
\end{equation}
If $\abs{\gamma_{jm}}\le1$ then every point $(x_j,y,z_m)$ with
$\cos y=\gamma_{jm}$
is a critical point of $\Phi_\lambda$, with Hessian
\begin{equation}\label{eq:hess}
\begin{pmatrix}A&B&C\\B&0&0\\C&0&-A\end{pmatrix},
\quad
\begin{aligned}
A&=2(-1)^m\lambda\cosh(\sqrt2x_j),\\
B&=(-1)^j\sin(y)\cosh(m\pi),\\
C&=(-1)^{j+1}\sqrt2\cos(y)\sinh(m\pi),
\end{aligned}
\end{equation}
which is traceless and satisfies
\begin{equation}\label{eq:det}
\det D^2\Phi_\lambda(x_j,y,z_m)
=AB^2=2(-1)^m\lambda\sin^2(y)\cosh^2(m\pi)\cosh(\sqrt2x_j).
\end{equation}
The point is nondegenerate iff $\sin y\ne0$, equivalently iff
$\abs{\gamma_{jm}}<1$. When it is nondegenerate, its Morse index is $2$ if
$m$ is even and $1$ if $m$ is odd.
\end{proposition}

\begin{proof}
$\cos x_j=0$ makes
\[
\partial_y\Phi_\lambda=-\cos x\sin y\cosh(\sqrt2z)
\]
vanish and reduces
\[
\begin{split}
\partial_z\Phi_\lambda
&=\sqrt2\cos x\cos y\sinh(\sqrt2z)
-\sqrt2\lambda\sin(\sqrt2z)\cosh(\sqrt2x)\\
&=-\sqrt2\lambda\sin(\sqrt2z)\cosh(\sqrt2x_j).
\end{split}
\]
The latter vanishes exactly at $z=z_m$. At this value,
\[
\begin{split}
\partial_x\Phi_\lambda
&=-\sin x\cos y\cosh(\sqrt2z)
+\sqrt2\lambda\cos(\sqrt2z)\sinh(\sqrt2x)\\
&=-(-1)^j\cos y\cosh(m\pi)
+(-1)^m\sqrt2\lambda\sinh(\sqrt2x_j),
\end{split}
\]
whose vanishing is~\eqref{eq:gamma}. The Hessian entries follow by direct
differentiation using $\cos x_j=0$, $\sin x_j=(-1)^j$,
$\cos(\sqrt2z_m)=(-1)^m$, $\sin(\sqrt2z_m)=0$; expanding~\eqref{eq:hess} along
the second row gives $\det=-B(-AB)=AB^2$. A traceless symmetric $3\times3$
matrix cannot have all eigenvalues of one sign, so $\det>0$ forces signature
$(+,-,-)$ (index $2$) and $\det<0$ forces $(-,+,+)$ (index $1$).
By~\eqref{eq:det}, the sign of $\det$ is that of $(-1)^m$.
\end{proof}

For each strictly admissible pair $(j,m)$, if
$\alpha_{jm}=\arccos\gamma_{jm}\in(0,\pi)$, then the solutions in $y$ are
$\pm\alpha_{jm}+2\pi\Z$. Thus the set has spacing $\pi$ in $x$, spacing
$\pi/\sqrt2$ in $z$, and two $y$-roots per period $2\pi$. The resulting
local lattice-density factor, used below on bounded rescaled regions, is
\begin{equation}\label{eq:rho}
\rho=\frac{1}{\pi}\cdot\frac{\sqrt2}{\pi}\cdot\frac{1}{\pi}=\frac{\sqrt2}{\pi^3}.
\end{equation}
The elementary estimates for $\sinh$ and $\cosh$ give, uniformly in $j,m$,
\[
\log\abs{\gamma_{jm}}
=\sqrt2\bigl(\abs{x_j}-\abs{z_m}\bigr)
+\log(\sqrt2\lambda)+O(1).
\]
Thus the boundary of the admissible set is described, to within a bounded
displacement, by the cone
\begin{equation}\label{eq:cone}
\abs{x}\le\abs{z}+\tfrac{1}{\sqrt2}\log\tfrac{1}{\sqrt2\lambda}.
\end{equation}

\subsection{Explicit stability constants}\label{ssec:stability}

Restrict to the selected set $\{(j,m):\abs{\gamma_{jm}}\le\tfrac12\}$, so
$\abs{\sin y}\ge\tfrac{\sqrt3}{2}$. Write
\[
U=\cosh(\sqrt2x_j)\ge\cosh(\pi/\sqrt2),\qquad
V=\cosh(m\pi)\ge1.
\]
The selection inequality gives
\[
\frac{\lambda U}{V}
\le\frac1{2\sqrt2}\coth(\sqrt2\abs{x_j})
\le\frac1{2\sqrt2}\coth(\pi/\sqrt2)<\frac38.
\]
The last bound is elementary: $\pi>3$ and $\sqrt2<3/2$ give
$\pi/\sqrt2>2$; also
$e>8/3$ gives $\coth 2<21/20$, while $\sqrt2>7/5$ gives
$(21/20)/(2\sqrt2)<3/8$.
Using $\cos y=\gamma_{jm}$ and $\abs{\sinh(m\pi)}\le V$, one has
$\abs C=\sqrt2\abs{\gamma_{jm}}\abs{\sinh(m\pi)}\le V/\sqrt2$.
Consequently
$\tfrac{\sqrt3}{2}V\le\abs{B}\le V$, and
$\abs{A}=2\lambda U<3V/4$. Let
$H_p=D^2\Phi_\lambda(p)$ and $\sigma_p=\sigmin(H_p)$, and let
$\norm{\cdot}_F$ denote the Frobenius norm. If $u,v$ are the two
eigenvalues other than one of absolute value $\sigma_p$, then
$2\abs{uv}\le u^2+v^2\le\norm{H_p}_F^2$. Hence
$\abs{\det H_p}\le\sigma_p\norm{H_p}_F^2/2$. Since
$\norm{H_p}_F^2=2(A^2+B^2+C^2)$, it follows that
\begin{equation}\label{eq:sigmin}
\sigma_p\ \ge\ \frac{\abs{A}B^2}{A^2+B^2+C^2}
\ >\ \frac{(2\lambda U)\tfrac34V^2}{(33/16)V^2}
\ =\ \frac8{11}\lambda U.
\end{equation}
The exponential representation gives
\[
\norm{D^3\Phi_\lambda(X)[v,v,\cdot]}
\le\left(\sum_\nu\abs{A_\nu}\abs{k_\nu}^3
e^{\operatorname{Re}(k_\nu\cdot X)}\right)\abs{v}^2.
\]
The majorant in parentheses has the exact closed form
\begin{equation}\label{eq:K}
K_\lambda(X)=8\cosh(\sqrt2z)+8\lambda\cosh(\sqrt2x),
\end{equation}
and on $\bar B(p,r)$ with $r\le0.1$,
\[
K_\lambda(X)\le e^{\sqrt2r}\,8(V+\lambda U)
<\frac76\cdot8\cdot\frac{11}{8}V=\frac{77}{6}V.
\]
Here we used $\cosh(s+t)\le e^{\abs t}\cosh s$. Also,
$e^{\sqrt2/10}<7/6$: indeed, $\sqrt2<3/2$ and
$\log(1+t)>t-t^2/2$ at $t=1/6$ give
$\sqrt2/10<3/20<11/72<\log(7/6)$.
Set
\[
r_p=\frac{48}{847}\frac{\lambda U}{V}
<\frac{18}{847}<0.0213.
\]
The preceding bound for $K_\lambda$ is therefore valid on $\bar B(p,r_p)$.
Moreover, if $K_p=\sup_{X\in\bar B(p,r_p)}K_\lambda(X)$, then
\[
\frac{\sigma_p}{K_p}
> \frac{(8/11)\lambda U}{(77/6)V}
=\frac{48}{847}\frac{\lambda U}{V}=r_p.
\]
Thus the radius hypothesis in Lemma~\ref{lem:quant} holds, and that lemma
gives the boundary margin
\begin{equation}\label{eq:delta}
\delta_p:=\frac{\sigma_p r_p}{2}
\ >\ \frac{192}{9317}\frac{\lambda^2U^2}{V}
\ >\ \frac1{50}\frac{\lambda^2U^2}{V}.
\end{equation}
The balls are pairwise disjoint. Indeed, under
$\abs{\gamma_{jm}}\le1/2$ one has
$\alpha_{jm}\in[\pi/3,2\pi/3]$, so the two interlaced $y$-sequences have
successive gaps $2\alpha_{jm}$ and $2\pi-2\alpha_{jm}$, both at least
$2\pi/3$. The minimal separation between distinct selected centres is
therefore
$\min(\pi,\pi/\sqrt2,2\pi/3)=2\pi/3>2$, whereas
$2r_p<36/847<0.043$.

\subsection{The Taylor remainder}

Let $T_D$ truncate the Taylor series at $0$ at total degree $D$. Comparing
homogeneous degrees in $\Delta\Phi_\lambda=0$ shows that every homogeneous
Taylor term is harmonic; hence $T_D\Phi_\lambda$ is a harmonic polynomial.
Put $E=\Phi_\lambda-T_D\Phi_\lambda$,
$S_D(u)=\sum_{n\ge D}u^n/n!$,
$W_1=\abs{x}+\abs{y}+\sqrt2\abs{z}$, and
$W_2=\sqrt2(\abs{x}+\abs{z})$.

\begin{lemma}[Taylor remainder]\label{lem:remainder}
\begin{equation}\label{eq:remainder}
\abs{\grad E(X)}\ \le\ 2S_D\bigl(W_1(X)\bigr)+2\lambda S_D\bigl(W_2(X)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
For one wave $Ae^{k\cdot X}$ the degree-$D$ Taylor polynomial at the origin is
$A\sum_{n\le D}(k\cdot X)^n/n!$, whose gradient is
$Ak\sum_{n\le D-1}(k\cdot X)^n/n!$; subtracting it from
$\grad(Ae^{k\cdot X})=Ake^{k\cdot X}$ leaves the gradient remainder
\[
Ak\sum_{n\ge D}\frac{(k\cdot X)^n}{n!}=A\,k\,S_D(k\cdot X)
\]
(note the index shift: the gradient of the degree-$D$ truncation is the
degree-$(D-1)$ truncation of the gradient, so the remainder still starts at
$n=D$). Here $k\in\mathbb{C}^3$ and $X\in\R^3$, and $\abs{k\cdot X}\le\abs k\abs X$
by the Cauchy--Schwarz inequality for the Hermitian inner product on $\mathbb{C}^3$,
$\abs k$ denoting the Hermitian norm; more precisely we use the sharper
coordinatewise bounds $\abs{k\cdot X}\le W_1(X)$ for each of the first eight
waves and $\abs{k\cdot X}\le W_2(X)$ for each of the remaining four. Since
$S_D$ has nonnegative coefficients, $\abs{S_D(z)}\le S_D(\abs z)$ for every
$z\in\mathbb{C}$, and $S_D$ is increasing on $[0,\infty)$; hence
$\abs{S_D(k\cdot X)}\le S_D(W_i(X))$ for the respective groups. As
$\abs k=2$ for all twelve waves, summing absolute values gives the two
prefactors $8\cdot(1/8)\cdot2=2$ and $4\cdot(\lambda/4)\cdot2=2\lambda$,
proving~\eqref{eq:remainder}.
\end{proof}

\begin{lemma}\label{lem:criterion}
A selected point $p$ satisfies
$\deg(\grad T_D\Phi_\lambda,B(p,r_p),0)=\pm1$ provided
\begin{equation}\label{eq:criterion}
2S_D\bigl(W_1(p)+0.043\bigr)+2\lambda S_D\bigl(W_2(p)+0.043\bigr)
<\frac1{50}\,
\frac{\lambda^2\cosh^2(\sqrt2x_j)}{\cosh(m\pi)}.
\end{equation}
\end{lemma}

\begin{proof}
The Euclidean Lipschitz constants of $W_1$ and $W_2$ are respectively
$\sqrt{1^2+1^2+(\sqrt2)^2}=2$ and
$\sqrt{(\sqrt2)^2+(\sqrt2)^2}=2$. Hence, for
$X\in\bar B(p,r_p)$,
\[
W_i(X)\le W_i(p)+2r_p<W_i(p)+0.043\qquad(i=1,2).
\]
Lemma~\ref{lem:remainder} and~\eqref{eq:criterion} therefore give
\[
\sup_{\bar B(p,r_p)}\abs{\grad T_D\Phi_\lambda-\grad\Phi_\lambda}
<\frac1{50}\frac{\lambda^2U^2}{V}<\delta_p.
\]
The final assertion of Lemma~\ref{lem:quant} now gives the stated degree.
\end{proof}

\subsection{The limiting region}

Define $\varphi(0)=-\infty$ and, for $u>0$,
\[
\varphi(u)=
\begin{cases}
1+\log u,&0<u\le1,\\
u,&u\ge1.
\end{cases}
\]

\begin{lemma}[Exponential rate of the Taylor tail]\label{lem:tailrate}
For $t\ge0$ let $S_D(t)=\sum_{k\ge D}t^k/k!$. Then
\[
\frac1D\log S_D(Du)\longrightarrow\varphi(u)
\]
locally uniformly for $u\in(0,\infty)$. Replacing $Du$ by $Du+c_D$, where
$(c_D)$ is bounded and the arguments are nonnegative, gives the same locally
uniform limit on $(0,\infty)$. In addition, for every $L<\infty$ there is a
sequence $\varepsilon_D(L)\to0$ such that, for $0<u\le L$,
\begin{equation}\label{eq:tailupper}
\frac1D\log S_D(Du)\le\varphi(u)+\varepsilon_D(L).
\end{equation}
At $u=0$, both $D^{-1}\log S_D(0)$ and $\varphi(0)$ are understood as
$-\infty$. Moreover,
\[
\frac1D\log\cosh(\sqrt2Du)\longrightarrow\sqrt2\abs u
\]
uniformly for $u$ in bounded intervals.
\end{lemma}

\begin{proof}
Fix $\eta>0$. If $0<u\le1-\eta$, consecutive terms in the tail have ratio at
most $u$, so
\[
\frac{(Du)^D}{D!}\le S_D(Du)
\le\frac1{1-u}\frac{(Du)^D}{D!}.
\]
Stirling's formula gives the limit $1+\log u$, uniformly on compact
subintervals of $(0,1)$. If $u\ge1+\eta$, then for all sufficiently large
$D$ the index $k=\lfloor Du\rfloor$ belongs to the tail. This single term,
together with the upper bound $S_D(Du)\le e^{Du}$, gives the
limit $u$, again by Stirling's formula, uniformly when $u$ is also bounded
above. On $[1-\eta,1+\eta]$, monotonicity of $S_D(Du)$ traps its logarithmic
rate between the rates at the two endpoints. Both limiting endpoint values
tend to $\varphi(1)=1$ as $\eta\downarrow0$, and $\varphi$ is continuous at
$1$. This proves local uniformity across $u=1$.

If $(c_D)$ is bounded, then $Du+c_D=D(u+c_D/D)$. On each compact subset of
$(0,\infty)$ the shifted arguments remain in a slightly larger compact subset,
so the local uniform convergence just proved and the uniform continuity of
$\varphi$ give the same limit.

For the additional uniform upper bound, if $0<u\le1$, every consecutive-term
ratio is at most $D/(D+1)$, and therefore
\[
S_D(Du)\le (D+1)\frac{(Du)^D}{D!}.
\]
After division by $D$ and use of Stirling's formula, the right side has rate
\[
1+\log u+O\left(\frac{\log D}{D}\right),
\]
where the error is independent of $u\in(0,1]$. For $1\le u\le L$, the bound
$S_D(Du)\le e^{Du}$ gives~\eqref{eq:tailupper} with zero error. This proves
the asserted uniform upper estimate; the assertion at $u=0$ is exact.
Finally,
\[
\tfrac12e^{\sqrt2D\abs u}\le\cosh(\sqrt2Du)
\le e^{\sqrt2D\abs u},
\]
which proves the last assertion.
\end{proof}

Take $\lambda=\lambda_D=e^{-\sqrt2\sigma D}$ with $\sigma\ge0$ fixed, and
rescale $Y=X/D$. Set
\[
w_1(Y)=\abs{y_1}+\abs{y_2}+\sqrt2\abs{y_3},\qquad
w_2(Y)=\sqrt2(\abs{y_1}+\abs{y_3}),\qquad
w(Y)=\max(w_1(Y),w_2(Y)).
\]
For a lattice centre $p=(x_j,y,z_m)$ and $Y=p/D$ in a fixed bounded set,
the elementary hyperbolic-function estimates give, uniformly,
\begin{equation}\label{eq:gamma-rate}
\frac1D\log\abs{\gamma_{jm}}
=\sqrt2\bigl(\abs{y_1}-\abs{y_3}-\sigma\bigr)+O(D^{-1}).
\end{equation}
The right side of the stability criterion~\eqref{eq:criterion} has rate
\begin{equation}\label{eq:margin-rate}
\frac1D\log\left(
\frac1{50}\frac{\lambda_D^2
\cosh^2(\sqrt2x_j)}{\cosh(m\pi)}\right)
=\sqrt2\bigl(2\abs{y_1}-\abs{y_3}-2\sigma\bigr)+O(D^{-1}).
\end{equation}
By Lemma~\ref{lem:tailrate}, the logarithmic upper rate of the left side
of~\eqref{eq:criterion} is at most
\[
\max\bigl(\varphi(w_1(Y)),\,
\varphi(w_2(Y))-\sqrt2\sigma\bigr)
\le\varphi(w(Y)).
\]
The last inequality uses $\sigma\ge0$ and monotonicity of $\varphi$.
Accordingly, the limiting region whose strict interior supplies stable lattice
centres is
\begin{equation}\label{eq:region}
\begin{aligned}
V(\sigma)&=\Bigl\{Y:\ \abs{y_1}\le\abs{y_3}+\sigma,\
\varphi(w(Y))\le\sqrt2\bigl(2\abs{y_1}-\abs{y_3}-2\sigma\bigr)\Bigr\},\\
w(Y)&=\max\bigl(\abs{y_1}+\abs{y_2}+\sqrt2\abs{y_3},\
\sqrt2(\abs{y_1}+\abs{y_3})\bigr).
\end{aligned}
\end{equation}
Thus~\eqref{eq:region} is deliberately conservative only in discarding the
nonpositive contribution $-\sqrt2\sigma$ from the second Taylor tail.

\begin{theorem}\label{thm:RD}
For every $\sigma\ge0$,
\[
R(D)\ \ge\ \bigl(\rho\cdot\vol V(\sigma)-o(1)\bigr)D^3,
\qquad\rho=\frac{\sqrt2}{\pi^3},
\]
as $D\to\infty$, and $R(D)\le(D-1)^3$ by affine B\'ezout.
\end{theorem}

\begin{proof}
We first justify the asymptotic count. The elementary argument in
Lemma~\ref{lem:wsmall} below shows, independently of the present theorem, that
$w<1$ throughout $V(\sigma)$, so $V(\sigma)$ is bounded. We also record why
its boundary has measure zero. Write
\[
a=\abs{y_1},\quad b=\abs{y_2},\quad c=\abs{y_3},\quad
q_\sigma(a,c)=\exp\bigl(\sqrt2(2a-c-2\sigma)-1\bigr).
\]
By the same lemma, on each of the eight orthants the region is described by
\[
\begin{gathered}
a,b,c\ge0,\qquad a-c-\sigma\le0,\\
a+b+\sqrt2c-q_\sigma(a,c)\le0,\qquad
\sqrt2(a+c)-q_\sigma(a,c)\le0,\qquad q_\sigma(a,c)<1.
\end{gathered}
\]
A boundary point either lies on a coordinate plane or makes one of the four
non-coordinate constraints in the display an equality. All are among
finitely many zero sets of nonzero real-analytic functions. Each such zero
set has three-dimensional
Lebesgue measure zero; hence $\partial V(\sigma)$ is null.

For the lower bound, there is nothing to prove if $\vol V(\sigma)=0$, so
assume that $\vol V(\sigma)>0$ and fix $\varepsilon>0$. The subset on which
both inequalities in~\eqref{eq:region} are strict has full measure in
$V(\sigma)$: the omitted equality sets are among the null real-analytic zero
sets just considered. We may therefore choose a finite union $\mathcal K$
of pairwise disjoint closed axis-parallel boxes, contained in this strict
subset, disjoint from a neighbourhood of the origin, and satisfying
$\vol(\mathcal K)>\vol V(\sigma)-\varepsilon$.
Indeed, approximate the open strict subset from within by finitely many boxes,
shrink the boxes slightly to make their closures disjoint, and remove a ball
about the origin of arbitrarily small volume. Compactness and the strict
inequalities give an $\eta>0$ such that on $\mathcal K$
\begin{equation}\label{eq:strict-margins}
\abs{y_1}\le\abs{y_3}+\sigma-\eta,\qquad
\varphi(w(Y))\le
\sqrt2(2\abs{y_1}-\abs{y_3}-2\sigma)-\eta.
\end{equation}
We first show that the relevant index pairs are admissible, \emph{before}
invoking Proposition~\ref{prop:lattice}; this ordering matters, because
$\gamma_{jm}$ must be known to lie in $[-1,1]$ before any critical point of the
form $(x_j,y,z_m)$ exists at all. Let $I_1\times I_2\times I_3$ be one of the
boxes constituting $\mathcal K$, and let $(j,m)$ be an index pair with
$x_j/D\in I_1$ and $z_m/D\in I_3$. The \emph{first} inequality
in~\eqref{eq:strict-margins} involves only $y_1$ and $y_3$, hence only $x_j$
and $z_m$, and may therefore be applied to such a pair with no reference to
$y$. Combining it with
\[
\frac1D\log\abs{\gamma_{jm}}
= \sqrt2\left(\frac{\abs{x_j}}D-
\frac{\abs{z_m}}D-\sigma\right)+O(D^{-1}),
\]
whose error is uniform because
$\log\abs{\sinh t}=\abs t+O(1)$ for $\abs t\ge\pi/\sqrt2$ and
$\log\cosh t=\abs t+O(1)$ on $\R$, we obtain
\[
\abs{\gamma_{jm}}\le\tfrac12
\]
for all sufficiently large $D$, uniformly over all such index pairs. In
particular $\abs{\gamma_{jm}}<1$, so Proposition~\ref{prop:lattice} does apply:
the two $y$-sequences $\pm\arccos(\gamma_{jm})+2\pi\Z$ are well defined, and
every point $p=(x_j,y,z_m)$ with $y$ in one of them is a nondegenerate critical
point of $\Phi_{\lambda_D}$ lying in the selected set of
Section~\ref{ssec:stability}. From here on we consider those points $p$ that
additionally satisfy $y/D\in I_2$, so that $p/D\in\mathcal K$.

To verify the Taylor criterion uniformly, put
$u_i=W_i(p)/D=w_i(p/D)$ for $i=1,2$. Since $\mathcal K$ avoids the origin,
$w$ has a positive minimum on $\mathcal K$. Thus, uniformly for
$p/D\in\mathcal K$ and also along sequences for which $u_i\to0$,
\[
\varphi(u_i+0.043/D)
\le\varphi(w(p/D)+0.043/D)
=\varphi(w(p/D))+o(1).
\]
Applying~\eqref{eq:tailupper} and using this estimate gives, uniformly on
$\mathcal K$,
\[
\begin{aligned}
\frac1D\log\bigl(2S_D(W_1(p)+0.043)
+2\lambda_D S_D(W_2(p)+0.043)\bigr)
&\le\varphi(w(p/D))+o(1),\\
\frac1D\log\left(
\frac1{50}\frac{\lambda_D^2
\cosh^2(\sqrt2x_j)}{\cosh(m\pi)}\right)
&=\sqrt2\left(\frac{2\abs{x_j}}D-\frac{\abs{z_m}}D-2\sigma\right)+o(1).
\end{aligned}
\]
The second margin in~\eqref{eq:strict-margins} therefore
implies~\eqref{eq:criterion} for all sufficiently large $D$. Every such point
contributes a ball of nonzero local degree, and the balls are pairwise disjoint
by Section~\ref{ssec:stability}.

It remains to count the centres in $D\mathcal K$. The $x$-coordinates have
spacing $\pi$, the $z$-coordinates have spacing $\pi/\sqrt2$, and for each
admissible pair $(j,m)$ as above --- for which $\abs{\gamma_{jm}}\le1/2$ has
already been established, so that $\arccos(\gamma_{jm})$ is defined --- the two
$y$-sequences are
$\pm\arccos(\gamma_{jm})+2\pi\Z$. Uniformly in their shifts, the number of
their points in the dilated interval $DI_2$ is
\[
\frac{D\abs{I_2}}{\pi}+O(1).
\]
Hence a box
$I_1\times I_2\times I_3$, after dilation by $D$, contains
\[
\frac{\sqrt2}{\pi^3}\abs{I_1}\abs{I_2}\abs{I_3}D^3+O(D^2)
\]
centres. Summing over the finitely many disjoint boxes gives
$\rho\vol(\mathcal K)D^3+O(D^2)$. For this fixed $\mathcal K$, the preceding
count supplies
$\rho\vol(\mathcal K)D^3+O(D^2)$ pairwise disjoint balls of nonzero local
degree. We now make the polynomial Morse without losing these balls.

For fixed $D$ there are finitely many selected balls, and the union $S$ of
their boundaries is compact. On $S$ the gradient of $T_D\Phi_{\lambda_D}$ is
bounded away from zero: by Lemma~\ref{lem:quant} applied to
$\Phi_{\lambda_D}$, $\abs{\grad\Phi_{\lambda_D}}\ge\delta_p$ on
$\partial B(p,r_p)$, while the criterion~\eqref{eq:criterion} bounds
$\abs{\grad E}<\delta_p$ there, so
\[
\abs{\grad T_D\Phi_{\lambda_D}}
\ \ge\ \abs{\grad\Phi_{\lambda_D}}-\abs{\grad E}
\ >\ 0
\qquad\text{on }S,
\]
and $\mu:=\min_S\abs{\grad T_D\Phi_{\lambda_D}}>0$ by compactness. If $Q$ is
a harmonic polynomial of degree at most $D$ with
$\sup_S\abs{\grad Q}<\mu$, then $\grad(T_D\Phi_{\lambda_D}+Q)$ does not vanish
on $S$ and is homotopic to $\grad T_D\Phi_{\lambda_D}$ through nonvanishing
fields there; hence every boundary degree is preserved. Since the space of
harmonic polynomials of degree at most $D$ is finite dimensional, all norms on
it are equivalent and this is an open condition on the coefficients of $Q$.

The function $\Phi_{\lambda_D}$ is even in each variable, so if $D$ is odd,
$T_D\Phi_{\lambda_D}=T_{D-1}\Phi_{\lambda_D}$. In this case first add a
sufficiently small nonzero harmonic homogeneous polynomial of degree $D$, for
example a scalar multiple of $\operatorname{Re}((x+iy)^D)$, viewed as a
polynomial independent of $z$. If $D$ is even,
the coefficient of $y^D$ in $T_D\Phi_{\lambda_D}$ is
$(-1)^{D/2}/D!\ne0$. Thus in either case we have, without changing any
selected boundary degree, a harmonic polynomial $P_D^0$ with nonzero
degree-$D$ part.
Choose an open coefficient neighbourhood $\mathcal U_D$ of $P_D^0$ small
enough that every selected boundary degree is preserved and every polynomial
in $\mathcal U_D$ has a nonzero degree-$D$ part.

Let $\mathcal P_D^{\mathrm{harm}}$ denote the space of real harmonic
polynomials of degree at most $D$. The universal evaluation map
\[
\mathcal F:\mathcal P_D^{\mathrm{harm}}\times\R^3\longrightarrow\R^3,
\qquad \mathcal F(P,x)=\grad P(x),
\]
is a submersion: varying the three linear coefficients changes its value by
an arbitrary vector in $\R^3$. Parametric
transversality~\cite{GuilleminPollack} therefore supplies a polynomial in
$\mathcal U_D$
for which $\grad P$ is transverse to $0$. Every real critical point is then
nondegenerate, and all selected boundary degrees remain nonzero. The real
critical set is both semialgebraic and discrete; since a semialgebraic set has
only finitely many connected components, this set is finite. Each selected
ball contains a distinct nondegenerate critical point, proving the lower bound.
Consequently, for every fixed $\mathcal K$ as above,
\[
\liminf_{D\to\infty}\frac{R(D)}{D^3}\ge\rho\vol(\mathcal K).
\]
Letting $\varepsilon\downarrow0$ proves the asserted lower bound.

Finally, for the upper bound, let $P$ be any real harmonic polynomial of
degree at most $D$. If $D\ge2$, the three components of $\grad P$ have degree
at most $D-1$. Every nondegenerate real critical point is an isolated nonsingular
solution of the same equations over $\mathbb C$. The affine B\'ezout
inequality for isolated solutions therefore bounds their number by
$(D-1)^3$. This form of the inequality remains valid when the common complex
zero set has positive-dimensional components. Indeed, take any finite
collection of nonsingular isolated zeros. A sufficiently small simultaneous
perturbation of the three equations preserves a zero near every member of this
collection. Within every such coefficient neighbourhood, the systems whose
degree-$(D-1)$ homogenizations meet properly in projective space form a dense
Zariski-open set. The usual projective B\'ezout
theorem then bounds the size of the collection by $(D-1)^3$. Since the
collection was arbitrary, the same bound holds for all nonsingular isolated
zeros of the original system. If $D=1$, the gradient is constant, so there
are no nondegenerate critical points. Taking the supremum over $P$ proves the
upper bound for $R(D)$.
\end{proof}

\section{The volume in closed form, and a certified constant}\label{sec:volume}

To make Theorem~\ref{thm:RD} quantitative, we first reduce
$\vol V(\sigma)$ to an explicit two-dimensional integral and then certify a
lower bound for that integral.

Throughout write $a=\abs{y_1}$, $b=\abs{y_2}$, $c=\abs{y_3}$ and
\begin{equation}\label{eq:Rac}
\mathcal R(a,c)=\exp\bigl(\sqrt2(2a-c-2\sigma)-1\bigr).
\end{equation}

\begin{lemma}[No exponential branch]\label{lem:wsmall}
On $V(\sigma)$ one has $w(Y)<1$ and $\mathcal R(a,c)<1$. Consequently,
membership in $V(\sigma)$ is equivalent to
\begin{equation}\label{eq:region-log}
a\le c+\sigma,\qquad w(Y)\le\mathcal R(a,c)<1.
\end{equation}
\end{lemma}

\begin{proof}
Always $w\ge\sqrt2(a+c)$. Suppose $w\ge1$; then $\varphi(w)=w$, so the
defining inequality gives $\sqrt2(a+c)\le w\le\sqrt2(2a-c-2\sigma)$, i.e.
$a+c\le2a-c-2\sigma$, i.e. $2c+2\sigma\le a$. Combined with
$a\le c+\sigma$ this yields $2c+2\sigma\le c+\sigma$, i.e. $c+\sigma\le0$.
For $\sigma>0$ this is impossible; for $\sigma=0$ it forces $c=0$ and then
$a=0$. But the defining inequality would then give $w\le0$, contradicting
$w\ge1$. Hence $w<1$ on $V(\sigma)$. If $w>0$, the second defining
inequality is therefore equivalent to
\[
1+\log w\le\sqrt2(2a-c-2\sigma),
\qquad\text{or equivalently}\qquad w\le\mathcal R(a,c).
\]
If $w=0$, both the defining inequality and $w\le\mathcal R(a,c)$ hold because
$\varphi(0)=-\infty$ and $\mathcal R(a,c)>0$. Moreover,
$a\le c+\sigma$ gives
\[
\sqrt2(2a-c-2\sigma)\le\sqrt2c\le w<1,
\]
so the exponent in~\eqref{eq:Rac} is negative and $\mathcal R<1$.
Conversely,~\eqref{eq:region-log} implies $w<1$; reversing
the preceding equivalence when $w>0$, and using the convention
$\varphi(0)=-\infty$ when $w=0$, recovers the two defining inequalities of
$V(\sigma)$.
\end{proof}

\begin{lemma}[Closed form]\label{lem:volform}
For every $\sigma\ge0$,
\begin{equation}\label{eq:volform}
\vol V(\sigma)=8\,I(\sigma),\qquad
I(\sigma)=\iint_{\Omega(\sigma)}\bigl(\mathcal R(a,c)-a-\sqrt2c\bigr)\,da\,dc,
\end{equation}
where
\[
\Omega(\sigma)=\bigl\{(a,c):0\le a\le c+\sigma,\ \ 0\le c,\
\ \sqrt2(a+c)\le\mathcal R(a,c)<1\bigr\},
\]
and the integrand is nonnegative on $\Omega(\sigma)$.
\end{lemma}

\begin{proof}
$V(\sigma)$ is invariant under each sign flip $y_i\mapsto-y_i$. The three
coordinate planes have measure zero, so its volume is eight times its volume
in the positive octant, where $a,b,c\ge0$ by definition. By
Lemma~\ref{lem:wsmall} the condition there is
$w\le\mathcal R<1$, i.e.\ both
$\sqrt2(a+c)\le\mathcal R$ and $a+b+\sqrt2c\le\mathcal R$. The first does not
involve $b$; together with $a\le c+\sigma$, with $c\ge0$, and with
$\mathcal R<1$ it defines $\Omega(\sigma)$. The
second gives the $b$-extent
$0\le b\le\mathcal R-a-\sqrt2c$. That extent is nonnegative on
$\Omega(\sigma)$, since $\sqrt2(a+c)\le\mathcal R$ implies
$\mathcal R-a-\sqrt2c\ge\sqrt2a-a=(\sqrt2-1)a\ge0$.
Integrating this fibre length in $(a,c)$ and applying Tonelli's theorem gives
the formula~\eqref{eq:volform}.
\end{proof}

\begin{lemma}[Exact inner integral]\label{lem:inner}
For fixed $a$ and $0\le c_1\le c_2$,
\begin{equation}\label{eq:inner}
\int_{c_1}^{c_2}\bigl(\mathcal R(a,c)-a-\sqrt2c\bigr)dc
=\frac{\mathcal R(a,c_1)-\mathcal R(a,c_2)}{\sqrt2}
-a\,(c_2-c_1)-\frac{c_2^2-c_1^2}{\sqrt2}.
\end{equation}
\end{lemma}

\begin{proof}
$\mathcal R(a,c)=\kappa(a)e^{-\sqrt2c}$ with
$\kappa(a)=\exp(\sqrt2(2a-2\sigma)-1)$, so
$\int\mathcal R\,dc=-\mathcal R/\sqrt2$; and
$\int(a+\sqrt2c)dc=ac+\tfrac{\sqrt2}{2}c^2=ac+c^2/\sqrt2$.
\end{proof}

\begin{proposition}[Positivity, by hand]\label{prop:posvol}
$\vol V(0)>0$. Hence $R(D)=\Theta(D^3)$ with no computation.
\end{proposition}

\begin{proof}
Take $\sigma=0$ and
\[
(y_1,y_2,y_3)=\left(\frac1{10},0,\frac{11}{100}\right).
\]
Here the second branch in the maximum defining $w$ is larger by
$(\sqrt2-1)/10$, so
\[
w=\frac{21\sqrt2}{100}<\frac13<e^{-1},
\qquad
\varphi(w)<0<\frac{9\sqrt2}{100}.
\]
(For example, the two elementary inequalities follow from
$63\sqrt2<100$ and $e<3$.)  Thus the second defining inequality is strict,
while $1/10<11/100$ makes the first one strict.
By continuity the strict inequalities continue to hold on a neighbourhood of
this point. Hence $V(0)$ contains a nonempty open set and has positive volume.
Theorem~\ref{thm:RD} then gives $R(D)=\Omega(D^3)$, while its affine B\'ezout
bound gives $R(D)=O(D^3)$.
\end{proof}

\begin{proposition}[Certified lower bound]\label{prop:cert}
\[
\rho\cdot\vol V(37/500)\ >\ 1.0172\times10^{-3},
\qquad
\rho\cdot\vol V(0)\ >\ 8.139\times10^{-4}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:volform},
$\rho\cdot\vol V(\sigma)=\frac{8\sqrt2}{\pi^3}I(\sigma)$, so it suffices to
bound $I(\sigma)$ below. Partition $[0,3/5]$ into $N$ exact rational cells
$[a_1,a_2]$ of equal length and, for each, set
\[
c_{\mathrm{lo}}=\max(0,a_2-\sigma),
\]
which guarantees $a\le c+\sigma$ for every $a\in[a_1,a_2]$ and
$c\ge c_{\mathrm{lo}}$. Every retained rectangle also satisfies
$\mathcal R<1$. Indeed, if $a_2\ge\sigma$, then throughout the rectangle
\[
\mathcal R(a,c)\le \mathcal R(a_2,a_2-\sigma)
=\exp\bigl(\sqrt2(a_2-\sigma)-1\bigr)
\le \exp(3\sqrt2/5-1)<1;
\]
if $a_2<\sigma$, then
$\mathcal R(a,c)\le\mathcal R(a_2,0)<e^{-1}<1$.
Here $3\sqrt2<5$. Since $\mathcal R$ is increasing in $a$ and decreasing in
$c$, the inequality
\begin{equation}\label{eq:cellcheck}
\sqrt2\,(a_2+c_{\mathrm{hi}})\ \le\ \mathcal R(a_1,c_{\mathrm{hi}})
\end{equation}
implies $\sqrt2(a+c)\le\mathcal R(a,c)$ for \emph{every}
$(a,c)\in[a_1,a_2]\times[c_{\mathrm{lo}},c_{\mathrm{hi}}]$; we take
$c_{\mathrm{hi}}$ to be any value for which~\eqref{eq:cellcheck} is verified,
obtained by bisection on the strictly decreasing function
$c\mapsto\mathcal R(a_1,c)-\sqrt2(a_2+c)$, whose derivative is
$-\sqrt2\mathcal R(a_1,c)-\sqrt2<0$. If the inequality does not hold
strictly at $c_{\mathrm{lo}}$, the cell is omitted; otherwise bisection in the
initial interval $[c_{\mathrm{lo}},c_{\mathrm{lo}}+2]$ returns a certified
directed point $c_{\mathrm{hi}}\ge c_{\mathrm{lo}}$ satisfying the
condition~\eqref{eq:cellcheck}; cells returning
$c_{\mathrm{hi}}=c_{\mathrm{lo}}$ are discarded, which is legitimate because
the integrand is nonnegative on $\Omega(\sigma)$. That interval is a valid
bracket: at its right endpoint $c\ge2$, so, using $a_1\le3/5$,
\[
\mathcal R(a_1,c)\le\exp\bigl(\sqrt2(6/5-2)-1\bigr)<\tfrac16<2\sqrt2
\le\sqrt2(a_2+c),
\]
where the first strict inequality follows from $\sqrt2>5/4$ and $e^2>6$.
Thus the bisected function is negative there. Using again monotonicity of
$\mathcal R$, on the resulting rectangle
\[
\mathcal R(a,c)-a-\sqrt2c\ \ge\ \mathcal R(a_1,c)-a_2-\sqrt2c ,
\]
whose $c$-integral over $[c_{\mathrm{lo}},c_{\mathrm{hi}}]$ is given exactly by
formula~\eqref{eq:inner}, with $a$ replaced by $a_2$ in the linear terms and
$a_1$ in $\mathcal R$. For $c\le c_{\mathrm{hi}}$, the cell condition also
gives
\[
\mathcal R(a_1,c)-a_2-\sqrt2c
\ge\sqrt2(a_2+c)-a_2-\sqrt2c=(\sqrt2-1)a_2\ge0.
\]
Summing the resulting lower bounds times the cell widths gives a
lower bound for $I(\sigma)$, because the cells are disjoint subsets of
$\Omega(\sigma)$ up to their measure-zero common boundaries, and the integrand
is nonnegative there
(Lemma~\ref{lem:volform}); any nonpositive cell bound may therefore be replaced
by zero.

The accompanying script implements this construction using Arb
ball arithmetic~\cite{Johansson} through \texttt{python-flint 0.9.0}, at
$200$-bit precision. It uses the exact rational inputs
$\sigma\in\{0,37/500\}$, $a_{\max}=3/5$, and $N=120000$. Lower and upper
enclosures of each exact cell endpoint are selected according to monotonicity:
the left endpoint is rounded down where it occurs in a lower bound for
$\mathcal R$, and the right endpoint is rounded up where it occurs in an
increasing bound. The underlying rational cells remain disjoint; rounding
enlarges only these
worst-case estimates. In particular, $c_{\mathrm{lo}}$ uses a lower enclosure
of $\sigma$. The cell condition and integrand use an upper enclosure of
$\sigma$, producing lower bounds for $\mathcal R$; the separate verification
of $\mathcal R<1$ uses a lower enclosure of $\sigma$, producing an upper bound
for $\mathcal R$. The bisection performs $90$ steps and returns a directed
point endpoint that is rechecked against~\eqref{eq:cellcheck}. The lower
endpoint of each cell width is used. Each antiderivative is evaluated as an
enclosing ball, after which only its certified lower endpoint is accumulated.
Finally, the program compares the accumulated lower-bound balls directly with
exact rational thresholds; decimal conversion is not used in any logical
decision. It certifies
\[
I(37/500)>2.7881\times10^{-3},\qquad
I(0)>2.23066\times10^{-3},
\]
and, by direct exact-threshold tests,
\[
\frac{8\sqrt2}{\pi^3}I(37/500)>1.0172\times10^{-3},\qquad
\frac{8\sqrt2}{\pi^3}I(0)>8.139\times10^{-4}.
\]
The nonauthoritative decimal diagnostics for the two latter quantities are
$1.01736092\times10^{-3}$ and $8.14001610\times10^{-4}$, respectively.
The script is \texttt{certificates/certify.py}; its sole external dependency
is pinned in \texttt{certificates/requirements.txt}.
\end{proof}

\begin{remark}\label{rem:trunc}
The truncation of the $a$-range to $[0,3/5]$ loses nothing for either certified
value of $\sigma$. Indeed, if $(a,c)\in\Omega(\sigma)$, then
$c\ge a-\sigma$, while Lemma~\ref{lem:wsmall} gives
$\sqrt2(a+c)\le w<1$. Therefore
\[
\sqrt2(2a-\sigma)\le\sqrt2(a+c)<1,
\qquad
a<\frac{1/\sqrt2+\sigma}{2}.
\]
For $\sigma\in\{0,37/500\}$ the last upper bound is less than $3/5$.
\end{remark}

\begin{corollary}\label{cor:RD}
As $D\to\infty$,
$R(D)\ge\bigl(1.0172\times10^{-3}-o(1)\bigr)D^3$; moreover,
$R(D)\le(D-1)^3$ for every $D\ge1$. In particular, for every
$c<1.0172\times10^{-3}$ one has $R(D)\ge cD^3$ for all sufficiently large
$D$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:RD} with $\sigma=37/500$ and use
Proposition~\ref{prop:cert}; the upper bound is the second assertion of that
theorem. The final statement follows because the $o(1)$ term tends to zero.
\end{proof}

\section{\texorpdfstring{$N(D)\le(D+1)(2D+1)$}{N(D) realization bound}}\label{sec:realization}

\begin{definition}
For $D\ge1$, let $N(D)$ be the least integer $N$ with the following property:
for every nonzero $h_D\in\Hl_D$, there are distinct nodes
$b_1,\ldots,b_N\in\R^3\setminus\{0\}$ and a vector
$w^*\in\R^N_{>0}$ for which the associated map $A$ in
Lemma~\ref{lem:coulomb} is surjective and
$A(w^*)=(0,\ldots,0,h_D)$. Theorem~\ref{thm:ND} below proves that such
integers exist. Surjectivity also gives the immediate lower bound
$N(D)\ge\dim W=D^2+2D$.
\end{definition}

\begin{theorem}\label{thm:ND}
Let $D\ge1$ and $0\ne h_D\in\Hl_D$. There are
$n_0=(D+1)(2D+1)$ distinct points $b_i\in\Sph$ and weights $w_i^*>0$
satisfying (R1) and (R2) of Lemma~\ref{lem:coulomb}, with degree-$D$
component equal to the prescribed polynomial $h_D$. The points may be chosen
independently of $h_D$. Consequently $N(D)\le(D+1)(2D+1)$.
\end{theorem}

\begin{proof}
\emph{Step 1 (a positive density).}
Let $d\sigma$ be normalized surface measure on $\Sph$. Symmetry of the zonal
harmonic and~\eqref{eq:zonal-reproduce} give
\[
(2l+1)\int_{\Sph}Z_l(b;x)h(b)\,d\sigma(b)=h(x),
\qquad h\in\Hl_l,\quad x\in\R^3.
\]
Choose
\[
c>(2D+1)\max_{b\in\Sph}\abs{h_D(b)},
\qquad g(b)=c+(2D+1)h_D(b)\quad(b\in\Sph),
\]
so $g$ is strictly positive. For fixed $x$, the function
$b\mapsto Z_l(b;x)$ belongs to $\Hl_l$. Its integral is zero for $l\ge1$ by
the mean value property. Orthogonality of distinct spherical-harmonic degrees
and the displayed reproducing identity therefore give, for $1\le l\le D$,
\begin{equation}\label{eq:targetmoments}
\int_{\Sph}g(b)Z_l(b;x)\,d\sigma(b)
=\begin{cases}
0,&l<D,\\
h_D(x),&l=D.
\end{cases}
\end{equation}

\emph{Step 2 (an exact positive cubature).}
Put $K=D+1$ and $M=2D+1$. Let $u_1,\ldots,u_K\in(-1,1)$ and
$v_1,\ldots,v_K>0$ be the Gauss--Legendre nodes and weights, normalized so that
\[
\int_{-1}^{1}p(u)\,du=\sum_{k=1}^{K}v_k p(u_k)
\qquad(\deg p\le2K-1).
\]
For $0\le j<M$, set $\phi_j=2\pi j/M$ and
\[
b_{k,j}=\left(\sqrt{1-u_k^2}\cos\phi_j,
\sqrt{1-u_k^2}\sin\phi_j,u_k\right),
\qquad W_{k,j}=\frac{v_k}{2M}.
\]
These $KM=(D+1)(2D+1)$ nodes are distinct, because the Gauss nodes are
distinct and lie strictly between the poles, and all their weights are
positive. We claim that
\begin{equation}\label{eq:product-cubature}
\int_{\Sph}p(b)\,d\sigma(b)
=\sum_{k=1}^{K}\sum_{j=0}^{M-1}W_{k,j}p(b_{k,j})
\qquad(\deg p\le2D).
\end{equation}
Indeed,
\[
\frac1M\sum_{j=0}^{M-1}e^{im\phi_j}
=\begin{cases}1,&m=0,\\0,&0<\abs m\le2D,\end{cases}
\]
so the discrete azimuthal average agrees with the continuous one for every
trigonometric polynomial of degree at most $2D$. By linearity it remains to
consider a monomial $x^\alpha y^\beta z^\gamma$ of total degree at most $2D$.
Its continuous azimuthal average is zero unless both $\alpha$ and $\beta$ are
even; when they are even,
it is
\[
C_{\alpha,\beta}(1-u^2)^{(\alpha+\beta)/2}u^\gamma
\]
for a constant $C_{\alpha,\beta}$, hence is a polynomial in $u$ of degree
$\alpha+\beta+\gamma\le2D$. The Gauss--Legendre rule is exact through degree
$2K-1=2D+1$, and $d\sigma=(4\pi)^{-1}\,d\phi\,du$, proving the
formula~\eqref{eq:product-cubature} and its normalization factor $1/(2M)$.

The function $g$ is the restriction of a polynomial of degree $D$, while
$Z_l(b;x)$ is a polynomial of degree $l$ in $b$. Thus, for fixed $x$ and
$1\le l\le D$, their product has degree at most $D+l\le2D$.
Equations~\eqref{eq:product-cubature} and~\eqref{eq:targetmoments} give
\[
\sum_{k,j} W_{k,j}g(b_{k,j})Z_l(b_{k,j};x)
=\int_{\Sph}g(b)Z_l(b;x)\,d\sigma(b).
\]
Thus $w_{k,j}^*:=W_{k,j}g(b_{k,j})>0$ realizes exactly
$A(w^*)=(0,\ldots,0,h_D)$, which is (R2).

\emph{Step 3 (full row rank).}
Define the evaluation map
\[
E:W\longrightarrow\R^{KM},\qquad
E(f_1,\ldots,f_D)*{k,j}=\sum*{l=1}^{D}f_l(b_{k,j}).
\]
We show that $E$ is injective. Suppose that
$f=\sum_{l=1}^D f_l$ vanishes at every node. The polynomial $f^2$ has degree
at most $2D$, so the exact cubature~\eqref{eq:product-cubature} and positivity
of its weights give
\[
\int_{\Sph}f(b)^2\,d\sigma(b)
=\sum_{k,j}W_{k,j}f(b_{k,j})^2=0.
\]
Hence $f$ vanishes identically on $\Sph$. Orthogonality of the different
spherical-harmonic degrees then gives $f_l=0$ for every $l$, proving
injectivity of $E$.

To pass from evaluation to the map $A$ in Lemma~\ref{lem:coulomb}, equip each
$\Hl_l$ with its $L^2(\Sph,d\sigma)$ inner product and $W$ with the orthogonal
direct-sum inner product. If $e_{k,j}$ denotes the corresponding coordinate
vector in $\R^{KM}$, the reproducing identity implies
\[
\left\langle A e_{k,j},(f_1,\ldots,f_D)\right\rangle_W
=\sum_{l=1}^{D}\frac{f_l(b_{k,j})}{2l+1}.
\]
If $(f_1,\ldots,f_D)\in\ker A^*$, the right-hand side vanishes at every node.
Injectivity of $E$, applied to the tuple
$(f_l/(2l+1))_{l=1}^{D}\in W$, forces every $f_l$ to vanish. Thus
$\ker A^*=\{0\}$, and finite-dimensional duality gives
$\operatorname{im}A=W$. This is (R1).
\end{proof}

\begin{remark}
The product rule is retained because it simultaneously gives positivity,
exactness, and the spanning property (R1). Conic Carath\'eodory can reduce a
particular positive representation to at most $\dim W$ nodes. Its surviving
columns, however, need not span $W$; if fewer than $\dim W$ survive, (R1)
necessarily fails. The strict positivity required in (R2) also prevents one
from simply restoring discarded nodes with zero weights. No such reduction
is used here.
\end{remark}

\begin{corollary}\label{cor:MR}
For every $D\ge1$,
\[
M\bigl(N(D)\bigr)\ge R(D),
\qquad
M\bigl((D+1)(2D+1)\bigr)\ge R(D).
\]
\end{corollary}

\begin{proof}
Let $P$ be a harmonic polynomial of degree at most $D$, and fix any finite
collection $p_1,\ldots,p_r$ of its nondegenerate real critical points. If
$r=0$, the desired inequality is immediate, so assume $r\ge1$. If $\deg P<D$,
choose any nonzero $h_D\in\Hl_D$. For all sufficiently small nonzero $t$, the
implicit function theorem continues the $p_j$ to distinct nondegenerate
critical points of $P+t h_D$. Replacing $P$ by one such perturbation when
necessary, and relabelling the continued critical points as
$p_1,\ldots,p_r$, we may therefore assume that its degree-$D$ part is nonzero
while retaining $r$ counted points.

The constant term of $P$ does not affect its critical points. Apply the
definition of $N(D)$ and Lemma~\ref{lem:coulomb} to the homogeneous components
of $P-P(0)$. For all sufficiently small $\varepsilon>0$, write
\[
F_\varepsilon(X)=\varepsilon^{-D}
\bigl(V_\varepsilon(\varepsilon X)-V_\varepsilon(0)\bigr).
\]
Lemma~\ref{lem:coulomb} gives $F_\varepsilon\to P-P(0)$ locally in
$C^\infty$, while the chain rule gives
\[
\grad_X F_\varepsilon(X)
=\varepsilon^{1-D}\grad V_\varepsilon(\varepsilon X).
\]
Thus the critical points of $F_\varepsilon$ correspond exactly, under
$X\mapsto\varepsilon X$, to those of $V_\varepsilon$. Since every
$p_j$ is isolated, choose pairwise disjoint closed balls $B_j=\bar B(p_j,s_j)$
\emph{centred at $p_j$} with $\Crit(P)\cap B_j=\{p_j\}$. Centring matters:
hypothesis (P2) of Theorem~\ref{thm:persist} requires that no critical point
of the limit lie on $\partial K$, and with $K=\bigcup_{j=1}^r B_j$ the only critical
points of $P$ in $K$ are the centres $p_j$, which lie in
$\operatorname{int}K$. Hypothesis (P1) holds because each $p_j$ is
nondegenerate. Apply Theorem~\ref{thm:persist} with $H=P-P(0)$,
$F=F_\varepsilon$, and $K=\bigcup_{j=1}^r B_j$; by its localized form, for
$\varepsilon$ small
$F_\varepsilon$ has exactly one nondegenerate critical point in each $B_j$, of the
same Morse index as $p_j$. Undoing the rescaling gives $r$ such points for
a potential of $N(D)$ distinct positive charges.

Finally fix the positive strengths and perturb the source locations
arbitrarily slightly. The submersion and compactness argument in
Proposition~\ref{prop:monotone} makes the full potential Morse with a finite
critical set, while the $r$ counted points persist. Hence $M(N(D))\ge r$.
Since $P$ and the finite collection were arbitrary, taking the supremum in
Definition~\ref{def:MR} proves $M(N(D))\ge R(D)$. Theorem~\ref{thm:ND} gives
$N(D)\le(D+1)(2D+1)$, and repeated application of
Proposition~\ref{prop:monotone} proves the second inequality.
\end{proof}

\section{Proof of the main theorem}\label{sec:main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let
\[
A_0=1.0172\times10^{-3},\qquad
N_D=(D+1)(2D+1)=2D^2+3D+1.
\]
Define
\[
\delta_D:=\max\Bigl(0,\ A_0-\frac{R(D)}{D^3}\Bigr)\ \ge\ 0 ,
\]
so that $R(D)\ge(A_0-\delta_D)D^3$ holds for \emph{every} $D\ge1$ by
construction, with no case distinction and no ad hoc enlargement of terms.
Corollary~\ref{cor:RD} states exactly that $R(D)/D^3\ge A_0-o(1)$, i.e.\ that
$\delta_D\to0$. Combining this
with Corollary~\ref{cor:MR} yields
\begin{equation}\label{eq:main-sequence}
M(N_D)\ge R(D)\ge(A_0-\delta_D)D^3.
\end{equation}

For an integer $n\ge6$, set
\[
x_n=\frac{\sqrt{8n+1}-3}{4},\qquad
D_n=\lfloor x_n\rfloor.
\]
Then $x_n\ge1$, and direct solution of the quadratic inequality gives
\[
N_D\le n\quad\Longleftrightarrow\quad D\le x_n
\qquad(D\in\Z_{\ge0}).
\]
Consequently $N_{D_n}\le n<N_{D_n+1}$, and repeated application of
Proposition~\ref{prop:monotone}, followed by~\eqref{eq:main-sequence}, gives
\begin{equation}\label{eq:main-floor}
M(n)\ge M(N_{D_n})\ge(A_0-\delta_{D_n})D_n^3.
\end{equation}

Since
\[
D_n=x_n+O(1)=\sqrt{n/2}+O(1),
\]
the numbers
\[
\theta_n=\frac{2\sqrt2\,D_n^3}{n^{3/2}}
\]
tend to $1$. They also satisfy $0<\theta_n\le1$: positivity follows from
$n\ge6$, while $N_{D_n}\le n$ and $N_D\ge2D^2$ give
$D_n\le\sqrt{n/2}$. Define
\[
\epsilon_n=
\frac{A_0(1-\theta_n)+\delta_{D_n}\theta_n}{2\sqrt2}.
\]
Since $D_n\to\infty$, one has $\delta_{D_n}\to0$; hence
$\epsilon_n\ge0$ and $\epsilon_n\to0$. Rewriting~\eqref{eq:main-floor} now
gives
\[
M(n)\ge
\left(\frac{A_0}{2\sqrt2}-\epsilon_n\right)n^{3/2}
=\bigl(3.596345089\ldots\times10^{-4}-\epsilon_n\bigr)n^{3/2}.
\]
This proves both the more precise constant and the boxed coefficient in
Theorem~\ref{thm:main}, with the asserted nonnegative error term.
For $2\le n<6$, setting $\epsilon_n=c_0$ extends the displayed inequality to
every $n$ in the domain of $M$ without affecting the limit.

Finally, Proposition~\ref{prop:posvol} and Theorem~\ref{thm:RD} with
$\sigma=0$ give $R(D)\ge cD^3$ for some $c>0$ and all sufficiently large $D$,
without numerical computation. Corollary~\ref{cor:MR} and the same choice of
$D_n$ then give $M(n)=\Omega(n^{3/2})$ with a computation-free positive
implicit constant.
\end{proof}

\begin{remark}[The $\lambda_D=1$ variant]
Taking $\sigma=0$, so that $\lambda_D=1$, and using the certified estimate
$\rho\vol V(0)>8.139\times10^{-4}$ from Proposition~\ref{prop:cert}, the same
argument gives
\[
M(n)\ge\bigl(2.877571046\ldots\times10^{-4}-o(1)\bigr)n^{3/2}.
\]
Here the $o(1)$ may again be taken nonnegative. This value uses the
computer-assisted certificate, but it requires no optimization over $\sigma$.
The qualitative positive constant in the final paragraph of the proof uses
only Proposition~\ref{prop:posvol}.
\end{remark}

\section{Scope of the result}

\subsection{Interpretation of the numerical constant}

Write
\[
c_0=\frac{1.0172\times10^{-3}}{2\sqrt2}
=3.596345089\ldots\times10^{-4}.
\]
Theorem~\ref{thm:main} gives a particular sequence $\epsilon_n\ge0$, with
$\epsilon_n\to0$, for which
$M(n)\ge(c_0-\epsilon_n)n^{3/2}$. If the error term is suppressed solely to
compare scales, then
\[
c_0n^{3/2}=kn
\quad\Longleftrightarrow\quad
n=\left(\frac{k}{c_0}\right)^2.
\]
Thus the leading term equals $n$ at approximately $7.73\times10^6$ and equals
$10n$ at approximately $7.73\times10^8$. These numbers are not finite-$n$
thresholds: the proof gives no effective rate for $\epsilon_n\to0$.

For comparison, Proposition~\ref{prop:degree} gives
$\#\Crit(V)=2m_1+n-1\ge n-1$ for every potential admitted in the definition of
$M(n)$, and the final paragraph of Proposition~\ref{prop:monotone} shows that
this class is nonempty. Hence $M(n)\ge n-1$ for every $n\ge2$. More strongly,
Arathoon, Ball, and Kvalheim~\cite[Proposition~1]{ABK} construct, for every
$m\ge0$, a $(3+2m)$-charge potential whose critical set is finite, has
cardinality at least $4+20m$, and consists entirely of nondegenerate points.
Together with Proposition~\ref{prop:monotone}, this gives the explicit bounds
\[
M(n)\ge
\begin{cases}
10n-26,&n\ge3\text{ odd},\\
10n-36,&n\ge4\text{ even}.
\end{cases}
\]
These linear estimates, unlike the bound in Theorem~\ref{thm:main}, are
explicit at each indicated $n$. The calculation above only locates the formal
leading-term crossover; it asserts no numerical dominance at those values.

\subsection{Limits of our method}

Theorem~\ref{thm:main} does not by itself furnish further violations of the
quadratic Maxwell benchmark, since $n^{3/2}=o(n^2)$. To state the obstruction
within the present two-stage method without conflating the extremal quantities
$R(D)$ and $N(D)$, let $r(D)$ denote the number of critical points retained
from a chosen degree-$D$ harmonic polynomial and let $s(D)$ denote the number
of sources used to realize it. Suppose, hypothetically, that
\[
r(D)\sim AD^3,\qquad s(D)\sim BD^p,\qquad A,B>0,\quad p>0.
\]
Since $s(D)\to\infty$, comparison with the literal benchmark
$(s(D)-1)^2$ gives
\begin{equation}\label{eq:scope-ratio}
\frac{r(D)}{(s(D)-1)^2}
\sim\frac{A}{B^2}D^{3-2p}.
\end{equation}
Consequently, $p<3/2$ forces this ratio to infinity, whereas $p>3/2$ forces it
to zero. If $p=3/2$, then $A>B^2$ gives an eventual strict improvement and
$A<B^2$ makes one impossible; the boundary case $A=B^2$ is not decided by
leading asymptotics. The affine B\'ezout bound also forces $A\le1$: writing
$r(D)$ for the number of critical points actually produced by a local model of
degree $D$, one has $r(D)\le R(D)\le(D-1)^3$, so $A=\lim r(D)/D^3\le1$.
Consequently a strict leading-order improvement at the boundary exponent would
in particular require $B<1$.

For the explicit cubature of Theorem~\ref{thm:ND},
$s(D)=N_D=(D+1)(2D+1)$. The affine B\'ezout bound
$r(D)\le R(D)\le(D-1)^3$ therefore gives the exact estimate
\[
\frac{r(D)}{(N_D-1)^2}
\le
\frac{(D-1)^3}{D^2(2D+3)^2}
\sim\frac1{4D}.
\]
Thus no improvement of the packet constant, even up to the B\'ezout ceiling,
can overcome this explicit quadratic realization cost. More generally, under
the power-law hypothesis above, equation~\eqref{eq:scope-ratio} shows that a
leading-order improvement over the quadratic benchmark would require
$s(D)=O(D^{3/2})$; the condition $s(D)=o(D^{3/2})$ is sufficient, while at the
boundary scale the leading constants and, in the equality case, lower-order
terms matter.

The rank obstruction in the present realization lemma is stronger than a
property of the particular product cubature. A realization using $s(D)$
sources and satisfying (R1) requires the linear map
$A:\R^{s(D)}\to W$ to be surjective. Hence $s(D)\ge\rank A=\dim W=D^2+2D$,
whether or not the nodes were selected as a function of the top homogeneous
term $h_D$. In particular, every realization retaining (R1) obeys
\[
\frac{r(D)}{(s(D)-1)^2}
\le\frac{(D-1)^3}{(D^2+2D-1)^2}
\sim\frac1D.
\]
Therefore a subquadratic source count cannot retain full surjectivity onto all
harmonic jets by varying only the weights. A lower-cost transfer would have to
abandon that requirement, for example by realizing only a structured family
of harmonic polynomials already known to carry $\Theta(D^3)$ critical points,
or by using a different target-dependent mechanism. The rank argument does
not exclude either possibility.

\subsection{Role of computation and reproducibility}

The exact certificates and a README file are in the directory \texttt{certificates/} in the public github repository
\href{https://github.com/shivakintali/Maxwell-Superlinear}{\nolinkurl{github.com/shivakintali/Maxwell-Superlinear}}

Exactly one logical step in the proof is computer-assisted: the explicit
lower bounds in Proposition~\ref{prop:cert}. As detailed in its proof, the
script uses Arb ball arithmetic through \texttt{python-flint 0.9.0} at
$200$-bit precision. Its rational parameters and final thresholds are entered
exactly; all branch decisions and pass--fail comparisons use Arb enclosures.
Conversions to ordinary floating point occur only when printing
nonauthoritative decimal diagnostics. With the pinned dependency in
\texttt{certificates/requirements.txt} installed, the certificate is
reproduced by running \texttt{python3 certificates/certify.py} from the
manuscript directory. The expected pass transcript and SHA-256 checksums are
recorded in \texttt{certificates/README.md}.

Proposition~\ref{prop:posvol} proves $\vol V(0)>0$ without computation.
Together with Theorem~\ref{thm:RD}, this proves $R(D)=\Theta(D^3)$; the argument
in Section~\ref{sec:main} then gives $M(n)=\Omega(n^{3/2})$ with a positive,
computation-free implicit constant. Thus ball arithmetic is used only for the
displayed numerical coefficient, not for the exponent. The certificate
source, requirements file, and reproduction README are intended to accompany
the manuscript as supplementary material. \\

{\bf Acknowledgements}: The author designed the details of the main construction, configurations and the proof strategy to achieve the $n^{3/2}$ growth bound (with an unknown positive constant) and manually prepared an initial draft. The author then used multiple AI tools (Claude, ChatGPT and two open-weight models with open-source harnesses) to find the relevant research papers and prompted these AI tools to work out the details of the equations and identify missing gaps. The author fixed those missing gaps and iteratively verified and expanded the proofs. When an AI tool was hallucinating, stuck, or going in the wrong direction, the author stopped that AI tool, corrected the intermediate \texttt{.md} files, added more specific new ideas and switched to a different AI tool with more detailed fresh prompts. Equations written by one AI tool were critiqued, verified and expanded by a completely different AI tool in an iterative manner, till the author was satisfied with their correctness and details. The code in the \texttt{certificates/} directory, to calculate the constant, was written by Claude Code and verified by the author. The author is solely responsible for the correctness of the proofs and the code.


\begin{thebibliography}{99}

\bibitem{AbanovEtAl}
A.~Abanov, N.~Hayford, D.~Khavinson, and R.~Teodorescu,
\emph{Around a theorem of F.~Dyson and A.~Lenard: energy equilibria for point
charge distributions in classical electrostatics},
Expo. Math. \textbf{39} (2021), no.~2, 182--196,
\href{https://doi.org/10.1016/j.exmath.2021.03.003}
{doi:10.1016/j.exmath.2021.03.003}.

\bibitem{ABK}
P.~Arathoon, G.~Ball, and M.~D.~Kvalheim,
\emph{The Maxwell conjecture is false},
arXiv:2607.27197 (2026),
\href{https://arxiv.org/abs/2607.27197}{arXiv:2607.27197}.

\bibitem{Bilogliadov}
M.~Bilogliadov,
\emph{Equilibria of Riesz potentials generated by point charges at the roots
of unity},
Comput. Methods Funct. Theory \textbf{15} (2015), no.~4, 471--491,
\href{https://doi.org/10.1007/s40315-015-0115-1}
{doi:10.1007/s40315-015-0115-1}.

\bibitem{EFO}
H.~Edelsbrunner, C.~D.~Fillmore, and G.~Oliveira,
\emph{Counting equilibria of the electrostatic potential},
Proc. London Math. Soc. \textbf{132} (2026), no.~5, e70163,
\href{https://doi.org/10.1112/plms.70163}{doi:10.1112/plms.70163}.

\bibitem{GNS}
A.~Gabrielov, D.~Novikov, and B.~Shapiro,
\emph{Mystery of point charges},
Proc. London Math. Soc. \textbf{95} (2007), no.~2, 443--472,
\href{https://doi.org/10.1112/plms/pdm012}{doi:10.1112/plms/pdm012}.

\bibitem{GNNS}
A.~Gabrielov, Dm.~Novikov, T.~Novikov, and B.~Shapiro,
\emph{From 12 to 6: sharpening the three-charge bound in Maxwell's problem},
arXiv:2607.28785 (2026),
\href{https://arxiv.org/abs/2607.28785}{arXiv:2607.28785}.

\bibitem{GhoshGoldbergHollender}
A.~Ghosh, P.~W.~Goldberg, and A.~Hollender,
\emph{Computing equilibrium points of electrostatic potentials},
in \emph{17th Innovations in Theoretical Computer Science Conference
(ITCS 2026)}, Leibniz International Proceedings in Informatics, vol.~362,
Article~69, 22~pp.,
\href{https://doi.org/10.4230/LIPIcs.ITCS.2026.69}
{doi:10.4230/LIPIcs.ITCS.2026.69}.

\bibitem{GuilleminPollack}
V.~Guillemin and A.~Pollack,
\emph{Differential Topology},
AMS Chelsea Publishing, Providence, RI, 2010,
reprint of the 1974 original.

\bibitem{Johansson}
F.~Johansson,
\emph{Arb: efficient arbitrary-precision midpoint-radius interval arithmetic},
IEEE Trans. Comput. \textbf{66} (2017), no.~8, 1281--1292,
\href{https://doi.org/10.1109/TC.2017.2690633}{doi:10.1109/TC.2017.2690633}.

\bibitem{Kiang}
T.-H.~Kiang,
\emph{On the critical points of non-degenerate Newtonian potentials},
Amer. J. Math. \textbf{54} (1932), no.~1, 92--109,
\href{https://doi.org/10.2307/2371080}{doi:10.2307/2371080}.

\bibitem{Killian}
K.~Killian,
\emph{A remark on Maxwell's conjecture for planar charges},
Complex Var. Elliptic Equ. \textbf{54} (2009), no.~12, 1073--1078,
\href{https://doi.org/10.1080/17476930903275946}
{doi:10.1080/17476930903275946}.

\bibitem{LeeTsai}
T.-L.~Lee and Y.-L.~Tsai,
\emph{Nine equilibrium points of four point charges on the plane},
Appl. Math. Lett. \textbf{132} (2022), Article~108207,
\href{https://doi.org/10.1016/j.aml.2022.108207}
{doi:10.1016/j.aml.2022.108207}.

\bibitem{Maxwell}
J.~C.~Maxwell,
\emph{A Treatise on Electricity and Magnetism}, vol.~1,
Clarendon Press, Oxford, 1873, \S\S~112--113.

\bibitem{MorseCairns}
M.~Morse and S.~S.~Cairns,
\emph{Critical Point Theory in Global Analysis and Differential Topology:
An Introduction},
Pure and Applied Mathematics, vol.~33,
Academic Press, New York--London, 1969.

\bibitem{Peretz}
R.~Peretz,
\emph{Application of the argument principle to Maxwell's conjecture for three
point charges},
Complex Variables and Elliptic Equations \textbf{58} (2013), no.~5,
715--725,
\href{https://doi.org/10.1080/17476933.2011.611939}
{\nolinkurl{doi:10.1080/17476933.2011.611939}}.

\bibitem{TsaiSpecial}
Y.-L.~Tsai,
\emph{Special cases of three point charges},
Nonlinearity \textbf{24} (2011), no.~12, 3299--3321.

\bibitem{TsaiEqual}
Y.-L.~Tsai,
\emph{Maxwell's conjecture on three point charges with equal magnitudes},
Phys. D \textbf{309} (2015), 86--98,
\href{https://doi.org/10.1016/j.physd.2015.07.007}
{doi:10.1016/j.physd.2015.07.007}.

\bibitem{UteshevYashina}
A.~Yu.~Uteshev and M.~V.~Yashina,
\emph{On Maxwell's conjecture for Coulomb potential generated by point
charges},
in \emph{Transactions on Computational Science XXVII}, Lecture Notes in
Computer Science, vol.~9570, Springer, Berlin--Heidelberg, 2016, 68--80,
\href{https://doi.org/10.1007/978-3-662-50412-3_5}
{doi:10.1007/978-3-662-50412-3\_5}.

\bibitem{Zolotov}
V.~Zolotov,
\emph{Upper bounds for the number of isolated critical points via the
Thom--Milnor theorem},
Anal. Math. Phys. \textbf{13} (2023), Paper No.~81, 18~pp.,
\href{https://doi.org/10.1007/s13324-023-00842-6}
{doi:10.1007/s13324-023-00842-6}.

\end{thebibliography}
\end{document}